\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,shapes.geometric}
\definecolor{Ink}{HTML}{1B3143}
\definecolor{Ocean}{HTML}{00686A}
\definecolor{Rust}{HTML}{A0401C}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\hypersetup{pdfauthor={Jack Kenter},pdftitle={The price of diversity in random assignment},pdfsubject={Separation and cost among near-optimal assignments},
  pdfkeywords={random assignment, diversity, packing, near-optimal solutions}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\PI}{Paper~I}
\newcommand{\cL}{\mathcal L}

\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {.75\baselineskip plus .18\baselineskip minus .15\baselineskip}%
  {-.48em}{\normalfont\itshape}}
\makeatother
\allowdisplaybreaks
\title{The price of diversity in random assignment}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\urladdr{https://orcid.org/0009-0006-9524-3903}
\date{January 1, 2027. Version 1. Preprint. Not peer reviewed.}

\begin{document}
\begin{abstract}
A planner must move at least a given number of workers to new jobs. How much
more than the cheapest such plan must each plan be allowed to cost before
there are two plans that really differ? Before there are exponentially many?
We take $n$ workers and $n$ jobs with independent mean-one exponential costs. A plan
must move at least $nd$ workers from the cheapest assignment, where $d\to0$
and $nd^2\to\infty$, and two plans count as different if they disagree about
more than $znd$ workers. For fixed $z>0$, the extra allowance per plan
has two limiting thresholds in units of $d^3$. With high probability a pair
exists above the first and none exists below it. Above the second, larger
threshold the number of mutually separated plans is exponential in $nd^2$.
Exactly at the second, the number tends to
infinity but its logarithm is $o(nd^2)$. If $z\to0$ after the matrix limit,
the two allowances are asymptotic to $c_2z^3d^3$ and $\frac92c_2z^3d^3$, with
$c_2\approx0.110838$. The factor $9/2$ compares allowances per plan, not
total bills or numbers of plans. Using estimates from my
earlier preprint on the cost of meeting a quota, we build one random graph before any
plan is chosen and compare all families of plans on it. Cutting and
repairing circuits then turns bounds on averages into bounds on every plan.
\end{abstract}
\maketitle

\section{How much does a real choice cost?}\label{sec:intro}

\subsection{A choice among eight workers}\label{sec:example}
Eight workers hold eight jobs at the least possible total cost. Workers 1
and 2 could trade jobs. So could 3 and 4, 5 and 6, and 7 and 8. These four
trades would add 1, 2, 3 and 4 to the total cost. Every other reassignment
is far too expensive to consider. Now at least four workers must move. The
cheapest plan makes the first two trades and costs 3 extra.

Suppose we want to offer a choice between two plans that disagree about
every worker. We set one spending limit, and each plan must respect it.
If we keep the cheapest plan, the other plan must make the last two trades
and costs 7, so the limit is 4 above the minimum. We do better by giving up
the cheapest plan. Combine the cheapest trade with the dearest one. Both
plans then cost 5, only 2 above the minimum (Figure~\ref{fig:example}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 on/.style={draw=Ink,fill=Ocean!30,minimum width=1.35cm,minimum height=.52cm,inner sep=0pt},
 off/.style={draw=Ink!45,dashed,minimum width=1.35cm,minimum height=.52cm,inner sep=0pt}]
 \foreach \x/\a/\b in {0/{1,2}/1,1.6/{3,4}/2,3.2/{5,6}/3,4.8/{7,8}/4}{
   \node at (\x,.98) {$\a$}; \node at (\x,.56) {$+\b$};}
 \node[anchor=east] at (-.95,.98) {Workers who trade};
 \node[anchor=east] at (-.95,.56) {Extra cost of the trade};
 \node[align=center] at (6.3,.77) {Total\\extra};
 \foreach \x in {0,1.6} \node[on] at (\x,0) {trade};
 \foreach \x in {3.2,4.8} \node[off] at (\x,0) {keep};
 \foreach \x in {0,1.6} \node[off] at (\x,-.68) {keep};
 \foreach \x in {3.2,4.8} \node[on] at (\x,-.68) {trade};
 \node[anchor=east] at (-.95,0) {Cheapest plan};
 \node[anchor=east] at (-.95,-.68) {Its only opposite};
 \node at (6.3,0) {3}; \node at (6.3,-.68) {7};
 \foreach \x in {0,4.8} \node[on] at (\x,-1.72) {trade};
 \foreach \x in {1.6,3.2} \node[off] at (\x,-1.72) {keep};
 \foreach \x in {0,4.8} \node[off] at (\x,-2.4) {keep};
 \foreach \x in {1.6,3.2} \node[on] at (\x,-2.4) {trade};
 \node[anchor=east] at (-.95,-1.72) {Balanced plan $A$};
 \node[anchor=east] at (-.95,-2.4) {Balanced plan $B$};
 \node at (6.3,-1.72) {5}; \node at (6.3,-2.4) {5};
 \draw[Ink,decorate,decoration={brace,amplitude=4pt}] (6.75,.2)--(6.75,-.88);
 \node[anchor=west,align=left] at (6.95,-.34) {limit is $4$ above\\the minimum};
 \draw[Ink,decorate,decoration={brace,amplitude=4pt}] (6.75,-1.52)--(6.75,-2.6);
 \node[anchor=west,align=left] at (6.95,-2.06) {limit is $2$ above\\the minimum};
\end{tikzpicture}
\caption{Two ways to offer plans that disagree about all eight workers.
Each row is a plan, and each plan moves four workers. The lower pair needs a
smaller limit, although neither of its members is the cheapest plan.}
\label{fig:example}
\end{figure}

This small problem already separates two notions of distance. Plans $A$ and
$B$ each move four workers from the original assignment, but they are eight
workers apart from each other. It also shows what we mean by an allowance.
The limit applies to each plan. We do not add the two bills, since only one
plan will be carried out.

If we ask for less disagreement, the same limit buys more plans. Number the
trades by cost. With allowance 2 and disagreement about at least four
workers, the plans that make trades $\{1,2\}$, $\{1,3\}$, $\{1,4\}$ and
$\{2,3\}$ all qualify together. In a large random problem the number of
available plans can grow without bound. \emph{What allowance buys two
genuinely different plans, and what allowance buys exponentially many?}

\subsection{The model}\label{sec:model}
Let $Y=(Y_{ij})$ be an $n\times n$ matrix of independent exponential
variables with mean one. Rows are workers and columns are jobs. A permutation
$\pi$ gives job $\pi(i)$ to worker $i$. All costs are totals. Let $\sigma$ be
the cheapest permutation, which is almost surely unique, and let
\[
 R_\pi=\sum_iY_{i,\pi(i)}-\sum_iY_{i,\sigma(i)}
\]
be the \emph{excess} of $\pi$. Write
$S_\pi=\{i:\pi(i)\ne\sigma(i)\}$ for the set of moved rows and
$x_\pi=|S_\pi|/n$ for its share of all rows. Two plans disagree about
$\dist(\pi,\tau)=|\{i:\pi(i)\ne\tau(i)\}|$ rows. The least excess that meets
the quota $d$ is
\[
 F_n(d)=\min\{R_\pi:x_\pi\ge d\}.
\]
Its minimizer is the \emph{quota winner}. It is known that
$F_n(d)\sim\kappa d^3$ in probability when $d\to0$ and $nd^2\to\infty$,
with $\kappa=0.532831235\ldots$ \cite[Theorem~1.1]{I}. This makes $d^3$ the
natural unit for an additional allowance. The set
\[
 \mathcal H_n(d,u)=\{\pi:x_\pi\ge d,\ R_\pi\le F_n(d)+ud^3\}
\]
is the \emph{shell} with allowance $u$. Each of its members meets the quota
and has its own budget $F_n(d)+ud^3$. We ask three questions about it.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item What allowance is needed for $m$ plans? Let $\Gamma_{n,m}(d,z)$ be the
least $u$ for which the shell contains $m$ plans with
$\dist(\pi_i,\pi_j)\ge znd$ for all $i<j$. Put $\Gamma_{n,m}=\infty$ if no
such family exists at any cost.
\item How many plans are there? Let $N_n(d,u,z)$ be the largest number of
shell members whose mutual distances are all \emph{strictly greater} than
$znd$.
\item How far apart can two plans be? Let $D_n(d,u)$ be the largest distance
between two shell members, divided by $nd$.
\end{itemize}
None of these definitions requires the quota winner to be one of the plans.

A \emph{window} is a pair of deterministic sequences
$0<b_n\le c_n\to0$ with $nb_n^2\to\infty$. Convergence \emph{uniformly on
windows} means that, for each window, the supremum of the error over
$d\in[b_n,c_n]$ tends to zero in probability. ``With high probability''
means with probability tending to one, simultaneously for all $d$ in the
window.

\subsection{The two thresholds}\label{sec:results}

Both threshold theorems use results from the extended preprint
\cite{I}, including estimates inside the proof of Lemma~11.5.
Table~\ref{tab:inputs} lists the inputs and where they enter.

\begin{theorem}[Thresholds at a fixed separation]\label{thm:main}
There are deterministic functions $\Gamma_2\le\Gamma_3\le\cdots$ and
$\Gamma_\infty=\lim_m\Gamma_m$ on $[0,\infty)$, each continuous and strictly
increasing from $0$ to $\infty$, with the following properties for every
fixed $z>0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item For each fixed $m\ge2$, $\Gamma_{n,m}(d,z)\to\Gamma_m(z)$ uniformly on
windows. Requiring distances strictly greater than $znd$ gives the same
limit.
\item Every finite threshold lies strictly below the limiting one:
$0<\Gamma_m(z)<\Gamma_\infty(z)$ for $m<\infty$. Also
$\Gamma_\infty(z)\le\Gamma_2(2z)$.
\item Fix $u\ge0$ and $m\ge2$. With high probability $N_n(d,u,z)\ge m$ if
$u>\Gamma_m(z)$, and $N_n(d,u,z)<m$ if $u<\Gamma_m(z)$. In particular the
number of plans is one below $\Gamma_2(z)$ and is bounded by a constant
depending on $u,z$ below $\Gamma_\infty(z)$. Moreover
\[
\begin{aligned}
 u=\Gamma_\infty(z):&\qquad N_n\to\infty\ \text{ and }\
          (nd^2)^{-1}\log N_n\to0
          \ \text{ in probability, uniformly on windows};\\
 u>\Gamma_\infty(z):&\qquad c\,nd^2\le\log N_n\le C\,nd^2
          \ \text{ with high probability},
\end{aligned}
\]
where $0<c\le C<\infty$ depend on $u$ and $z$.
\item For fixed $u\ge0$, $D_n(d,u)\to\Gamma_2^{-1}(u)$ uniformly on windows.
\item The finite thresholds approach the limiting one at rate $1/m$:
$m[\Gamma_\infty(z)-\Gamma_m(z)]\to\ell_z$, where
$\ell_z=z\,\Gamma_{\infty,-}'(z)\in(0,\infty)$ and $\Gamma_{\infty,-}'$ is
the left derivative. Consequently, for every $\eta>0$,
\[
 \lim_{v\downarrow0}\ \limsup_{n\to\infty}\
 \Pr\Bigl\{\sup_{b_n\le d\le c_n}
   \bigl|v\,N_n(d,\Gamma_\infty(z)-v,z)-\ell_z\bigr|>\eta\Bigr\}=0 .
\]
\end{enumerate}
\end{theorem}

Two cases are not decided. At a finite threshold, $u=\Gamma_m(z)$ with
$m<\infty$, the theorem does not say whether $N_n\ge m$. Above
$\Gamma_\infty(z)$ it does not say that $\log N_n/(nd^2)$ converges.

Since $\Gamma_\infty$ is continuous and vanishes at zero, every fixed allowance
$u>0$ exceeds $\Gamma_\infty(z)$ for some fixed $z>0$. So any positive allowance
admits exponentially many separated plans, if the required separation is small
enough.

When the required separation is small, the thresholds follow a cubic law.
Its coefficient comes from the function that governs a single plan. By
\cite[Theorem~1.3]{I} there is a unique continuous survival function $H$ on
$\R$ with $H(x)+1-H(-x)=O(x^{-3})$ as $x\to\infty$ and
\begin{equation}\label{eq:H}
 H'(x)=\lambda\bigl[(1-H(x))M_H(x)-H(x)M_H(-x)\bigr],\qquad
 M_H(x)=\int_x^\infty H(y)\,dy,\qquad \lambda=\tfrac23 .
\end{equation}

\begin{theorem}[Small separations]\label{thm:small}
Let
\begin{equation}\label{eq:IK}
 I=\int_{\R}(-H'(x))H(-x)\,dx,\qquad
 K=\int_{\R}(-H'(x))H(-x)[H(x)+H(-x)]\,dx ,
\end{equation}
and $c_2=\lambda K/(12I^3)=K/(18I^3)=0.110837650\ldots$. As $z\downarrow0$,
\begin{equation}\label{eq:small}
 \Gamma_2(z)\sim c_2z^3,\qquad
 \frac{\Gamma_m(z)}{\Gamma_2(z)}\longrightarrow
      \frac{9m(m-1)}{2(m+1)^2}\quad(m\ge2\text{ fixed}),\qquad
 \frac{\Gamma_\infty(z)}{\Gamma_2(z)}\longrightarrow\frac92 .
\end{equation}
Relative to these leading terms the convergence is uniform over
$2\le m\le\infty$. For each fixed $m$, $\Gamma_{m+1}(z)>\Gamma_m(z)$ for all
sufficiently small $z>0$.
\end{theorem}

Theorem~\ref{thm:small} concerns the deterministic functions of
Theorem~\ref{thm:main}. So $n\to\infty$ is taken first, at fixed $z$. For
the infinite family, $m\to\infty$ comes second and $z\to0$ last.
Figure~\ref{fig:thresholds} places the thresholds on one axis.
Appendix~\ref{app:arithmetic} certifies the digits of $c_2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.45cm,y=1cm,font=\small,>=Stealth]
 \fill[Ink!7] (0,0) rectangle (1,.7);
 \fill[Ocean!18] (1,0) rectangle (4.5,.7);
 \fill[Rust!28] (4.5,0) rectangle (5.8,.7);
 \draw[->,Ink,thick] (0,0)--(6,0) node[right] {$u$};
 \foreach \m in {4,5,...,20}{
   \pgfmathsetmacro{\p}{4.5*\m*(\m-1)/((\m+1)*(\m+1))}
   \draw[Ink,line width=.4pt] (\p,0)--(\p,.7);}
 \draw[Ink,thick] (0,-.1)--(0,.85);
 \draw[Ink,thick] (1,-.1)--(1,.85);
 \draw[Ink,thick] (1.6875,-.1)--(1.6875,.7);
 \draw[Rust,very thick] (4.5,-.1)--(4.5,.85);
 \node at (.5,.35) {one plan};
 \node[align=center] at (5.15,.35) {exponentially\\[-2pt]many plans};
 \node[anchor=south] at (2.75,.76) {a bounded number of plans};
 \node[anchor=north,align=center] at (0,-.12) {$0$\\quota\\winner};
 \node[anchor=north,align=center] at (1,-.12) {$\Gamma_2$\\a pair};
 \node[anchor=north,align=center] at (1.6875,-.12) {$\Gamma_3$\\three};
 \node[anchor=north] at (2.16,-.12) {$\Gamma_4$};
 \node[anchor=north] at (2.5,-.12) {$\Gamma_5$};
 \node[anchor=north] at (3.347,-.12) {$\Gamma_{10}$};
 \node[anchor=north] at (3.878,-.12) {$\Gamma_{20}$};
 \node at (4.2,.35) {$\cdots$};
 \node[anchor=north,align=center] at (4.5,-.12)
   {$\Gamma_\infty$\\number $\to\infty$,\\logarithm $o(nd^2)$};
 \draw[<->,Ink] (0,-1.72)--(1,-1.72) node[midway,below] {$\approx c_2z^3$};
 \draw[<->,Rust,thick] (0,-2.42)--(4.5,-2.42) node[midway,below] {$\approx\frac92\,c_2z^3$};
 \draw[Ink!50,dotted,thick] (0,-1.45)--(0,-2.55) (1,-1.0)--(1,-1.85) (4.5,-1.55)--(4.5,-2.55);
\end{tikzpicture}
\caption{The allowance $u$ per plan, in units of $d^3$ above the common
baseline $F_n(d)$. The ticks mark $\Gamma_2,\dots,\Gamma_{20}$ and
$\Gamma_\infty$. They are drawn to scale for small $z$, at the limiting
multiples $9m(m-1)/(2(m+1)^2)$ of $\Gamma_2$. Both arrows start at the quota
winner. The ratio of their lengths is $9/2$ in the limit $z\downarrow0$,
taken after the matrix limit.}
\label{fig:thresholds}
\end{figure}

\subsection{What the factor \texorpdfstring{$9/2$}{9/2} compares}\label{sec:ninehalves}
Fix a small $z$. For very large $n$, a separated pair needs a budget of about
$(\kappa+c_2z^3)d^3$ per plan. Exponentially many separated plans need about
$(\kappa+\frac92c_2z^3)d^3$ per plan. The factor $9/2$ compares the two
\emph{additions} to the same baseline.
\begin{center}\small\smallskip
\begin{tabular}{@{}lccccccc@{}}
\toprule
Number of plans $m$ & 2&3&4&5&10&20&$\infty$\\
\midrule
Limit of $\Gamma_m(z)/\Gamma_2(z)$ as $z\downarrow0$ & 1&1.6875&2.16&2.5&3.347&3.878&4.5\\
\bottomrule
\end{tabular}\medskip
\end{center}
It is not a ratio of full bills, which tends to one as $z\downarrow0$. It
is not a prediction for the eight-worker example or for any other
particular matrix. It also says nothing about how many more plans there are
in the second case than in the first.

The cube is as informative as the constant. Here is an obvious way to find a
second plan. Keep the quota winner and take the cheapest plan with the larger
quota $(1+z)d$. The winner moves $(1+o(1))nd$ rows, so by the triangle
inequality the two plans are at least $(z-o(1))nd$ apart. The allowance is
then about $\kappa[(1+z)^3-1]$, which is close to $3\kappa z$ for small $z$.
The least allowance is of order $z^3$. It is cheap to offer a choice if both
plans may give up a little.

Section~\ref{sec:families} derives the constant. Here is the outline. Pay a
small reward $b$ for each disagreement, averaged over pairs of plans. Call a
row \emph{contested} if some of the $m$ plans move it and others do not. At
leading order, the number of plans that move a contested row is equally
likely to be $1,2,\dots,m-1$. A contested row then contributes average pair
disagreement $(m+1)/(3(m-1))$, which falls from $1$ to $1/3$ as $m$ grows.
There are more contested rows than for a pair, by the factor
$\sqrt{2(m-1)/m}$, which rises to $\sqrt2$. A small price therefore buys
$\sqrt2/3$ as much average disagreement in a large family as in a pair. The
allowance needed for a given separation depends on the inverse square of this
factor, and $(3/\sqrt2)^2=9/2$.

\subsection{Why the separation is fixed first}\label{sec:order}
At finite $n$, very small separations behave differently.

\begin{proposition}[A finite obstruction]\label{prop:finite}
Let $n\ge2$, $0<d\le1$, $z>0$, $C>0$ and $s=znd$. Then
\[
 \Pr\{\Gamma_{n,2}(d,z)>Cz^3\}\ \ge\ \exp(-4Cs^2/n).
\]
\end{proposition}

If $s$ is of order $\sqrt n$ or smaller, the right side stays away from
zero for every $C$. So $\Gamma_{n,2}(d,z_n)/z_n^3$ cannot converge in
probability to a finite constant unless $z_nnd/\sqrt n\to\infty$. This is a
necessary condition. We do not claim that it is sufficient. The short proof
is in Section~\ref{sec:finite}.

\subsection{Earlier work}\label{sec:earlier}
Aldous and Percus \cite{AP} asked how the cost of a combinatorial
optimization problem grows as one moves away from the optimum. For mean-field
matching they found cubic scaling by combining mathematical analysis with
numerics. D'Ambrosio \cite[Theorem~B]{DA} and I \cite[Theorem~1.3]{I}
independently obtained the coefficient $\kappa$ by taking the matrix
limit first and $d\to0$ second. Here I use my result for moving
windows \cite[Theorem~1.1]{I}. My proofs do not rely on D'Ambrosio's
paper.

How far apart can two plans be at the \emph{same} quota?
In the extended edition of \cite[Corollary~18.3]{I}, a vanishing
excess above the limiting cost curve forces agreement on all but
$o(n)$ rows. I obtained this assignment result independently of Nie,
who proves stability for more general factors and cost laws
\cite[Theorem~1.2]{Nie} and studies overlap at \emph{different}
quotas \cite[Theorem~1.5]{Nie}. I do not use his results here.
When $d$ shrinks, a separation of
order $nd$ is already $o(n)$. We price that smaller separation
above the minimum on the observed matrix. For methods of generating
diverse solutions in deterministic optimization see
den Hertog et al.~\cite[\S\S2.3--2.4]{diverse}.

Several results pack or count assignments without a quota.
Chatterjee and Ray \cite[Proposition~3.5.2]{CR} prove tightness of
the packing number at a fixed positive fractional separation and
slack $O(1/n)$ above the unconstrained optimum. Shkrob
\cite[Corollary~1.4]{S} counts assignments at a fixed positive slack with no
separation requirement. For a shrinking excess budget $u^3$ with $nu^2\to\infty$,
\cite[Theorem~2]{Thermal} counts all assignments within budget, however
similar. At this scale \cite[extended edition, Theorem~P.1]{I} gives
exponentially many separated assignments for a suitable constant multiple
of the budget. Here \emph{each} plan must meet the quota. We measure the
additional allowance above the realized quota minimum $F_n(d)$.

\subsection{How the proof works}\label{sec:route}
The members of a family are chosen after the whole matrix has been seen, and
they may be chosen together. There are four obstacles. Figure~\ref{fig:map}
shows how the sections depend on one another.

\emph{One random model must serve all plans.} We cannot approximate the
matrix separately for each plan, because two plans that use the same
reassignment must see the same price. Section~\ref{sec:graph} builds one
random graph before any plan is selected and compares every family with it.

\emph{Prices control only averages.} In Section~\ref{sec:prices} we reward
quota and disagreement at fixed prices. This turns $m$ plans into one flow
on a random tree and gives a limiting cost for a family whose
\emph{average} quota and \emph{average} pair distance are prescribed.

\emph{Every plan must obey its own constraints.} Section~\ref{sec:recover}
cuts long alternating circuits, exchanges pieces between plans, and repairs
the few broken matches. Exchanging whole circuits can fail.

\emph{The constant needs a second-order balance.} Section~\ref{sec:pair}
studies the few rows on which two plans disagree at a small price $b$. The
first-order effect cancels, and a quadratic term fixes their number at order
$\sqrt b$. Section~\ref{sec:families} extends this to $m$ plans, and
Section~\ref{sec:count} counts plans near and above $\Gamma_\infty$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={draw=Ink,rounded corners=2pt,align=center,inner sep=4pt,minimum height=1.15cm},
 res/.style={box,fill=Ocean!14,thick},
 inp/.style={box,dashed}]
 \node[inp,text width=2.6cm] (in) at (0,0) {\PI: chart, repair,\\contact bounds};
 \node[box,text width=2.75cm] (g) at (4.0,0) {\S\ref{sec:graph}: one graph\\before any choice};
 \node[box,text width=2.75cm] (p) at (8.0,0) {\S\ref{sec:prices}: prices give\\average costs $C_m$};
 \node[box,text width=2.75cm] (r) at (12.0,0) {\S\ref{sec:recover}: cut, balance\\and repair plans};
 \node[box,text width=2.75cm] (f) at (4.0,-2.2) {\S\ref{sec:families}: families of\\$m$ ordered plans};
 \node[box,text width=2.75cm] (t) at (8.0,-2.2) {\S\ref{sec:pair}: contested\\rows of a pair};
 \node[box,text width=2.75cm] (c) at (12.0,-2.2) {\S\ref{sec:count}: count plans\\near $\Gamma_\infty$};
 \node[res,text width=5.0cm] (small) at (6.0,-4.3) {Theorem~\ref{thm:small}: $c_2$ and\\the ratio $9/2$};
 \node[res,text width=4.3cm] (main) at (11.6,-4.3) {Theorem~\ref{thm:main}: thresholds,\\equality and growth};
 \draw[->] (in)--(g); \draw[->] (g)--(p); \draw[->] (p)--(r);
 \draw[->] (r)--(c); \draw[->] (p)--(t); \draw[->] (t)--(f);
 \draw[->] (t)--(c);
 \draw[->] (t.south)--(t.south|-small.north);
 \draw[->] (f.south)--(f.south|-small.north);
 \draw[->] (c.south)--(c.south|-main.north);
\end{tikzpicture}
\caption{Dependencies between the sections. Dashed: imported results.
Shaded: conclusions. Section~\ref{sec:pair} uses only the price formula of
Section~\ref{sec:prices}. The arrow from Section~\ref{sec:pair} to
Section~\ref{sec:count} carries one fact, $\Gamma_2(z)>0$.}
\label{fig:map}
\end{figure}

\paragraph{What is imported.} Throughout, \PI{} means the \emph{extended
edition} of \cite{I}. Its scalar theorem alone would not be enough. We also
use estimates that appear inside its proofs. Table~\ref{tab:inputs} lists
them. We do not use the assertion on p.~61 of that edition that
acceptance is independent of destination rank. At rank $v$ the
probability is $1-v^2$. Lemma~\ref{lem:twothirds} integrates out
the marks only after specifying what is held fixed.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.35\linewidth}>{\raggedright\arraybackslash}p{.45\linewidth}l@{}}
\toprule
Input from \PI{} & What it supplies & Used in\\
\midrule
Theorems 1.1, 1.3 & $F_n(d)\sim\kappa d^3$, the price form, and $H$ & \S\S\ref{sec:prices}--\ref{sec:count}\\
Section 3: Lemma 3.8, Prop.~3.10 & free moves and independent row packets & \S\ref{sec:graph}\\
Lemmas 11.1--11.3 & coverage, bounded potentials, budgets & \S\S\ref{sec:graph}, \ref{sec:count}\\
Section 11.3 and Prop.~11.4 & the three-wave sample of the matrix & \S\ref{sec:graph}\\
Proof of Lemma 11.5, pp.~53--57 & contacts, allocation, and mistakes, all before optimization & \S\ref{sec:graph}\\
Theorem P.1, pp.~132--134 & jump and count bounds for all cheap plans & \S\S\ref{sec:graph}, \ref{sec:recover}, \ref{sec:count}\\
Lemmas 8.1, 8.2, 9.1, 9.2, Thm.~9.3 & patching, local rules, scalar tree solution & \S\S\ref{sec:prices}, \ref{sec:pair}, \ref{app:tails}\\
Proof of Theorem 18.1, pp.~86--88 & conditional coupling of marks at an edge & \S\ref{sec:pair}\\
Lemmas 10.1, 10.2 and Section 10.3 & slack test, type independence, unique $H$ & \S\S\ref{sec:pair}, \ref{sec:families}, \ref{app:tails}\\
\bottomrule
\end{tabular}\medskip
\caption{Results used from \PI. Every proof below is conditional on them.}
\label{tab:inputs}
\end{table}

\paragraph{Notation.} We use $Q=nd$ for the quota in rows, $h=1/d$ for the
length of a typical free chain, and $L=nd^2=Q/h$ for the number of paid
moves. For a plan put $r_\pi=x_\pi/d=|S_\pi|/Q$ and $c_\pi=R_\pi/d^3$. The
letters $C,c$ denote positive constants that may change. In
Section~\ref{sec:graph}, $\Lambda$ is a large cutoff and $\tau$ a small bin
size. They are fixed before $L$ and $h$ grow.

\section{One random graph for every plan}\label{sec:graph}

This section replaces the matrix by a simpler random graph, simultaneously
for all families of $m$ plans. The replacement is made before the plans are
chosen. That order is the main point. A selected reassignment has already
passed the tests that made it useful, so its randomness can no longer be
treated as fresh.

\subsection{Free moves and jumps}\label{sec:chart}
Relabel the columns so that $\sigma$ is the identity. Choose a root row $o$
uniformly at random, independently of $Y$. Give the arc $i\to j$ the weight
$Y_{ij}-Y_{ii}$, the change in cost when row $i$ takes column $j$. Cycles
have positive weight because $\sigma$ is the unique optimum. Let $-q_i$ be
the weight of the shortest path from $i$ to $o$, and put
$U_i=n(q_i-\bar q)$, where $\bar q$ is the average. Then
\begin{equation}\label{eq:chart}
 c_{ij}=nh\Bigl(Y_{ij}-Y_{ii}-\frac{U_j-U_i}{n}\Bigr)\ge0\quad(i\ne j),
 \qquad c_{ii}=0,\qquad
 \sum_ic_{i,\pi(i)}=nhR_\pi=L\,c_\pi .
\end{equation}
The potentials $U$ cancel around every permutation, which gives the sum. We
call $c_{ij}$ the \emph{chart cost}. It is zero on the arcs of the
shortest-path tree, so each row other than $o$ has exactly one free arc. The
other arcs with $i\ne j$ are \emph{jumps}. A plan that moves many rows cheaply
follows long chains of free arcs and pays for occasional jumps.

\PI, Section~3 describes the joint law. Order the rows by decreasing $U$.
Given $U$, the rows have independent \emph{packets}. The packet of row $i$
consists of its diagonal entry, the prefix of eligible columns
$\{j:U_j>U_i-nY_{ii}\}$, and a uniform element $f(i)$ of that prefix. The free
arc out of $i$ is $i\to f(i)$, except when $i$ lies on a cycle of the map
$f$. Call such rows \emph{cyclic}. Neither $f$ nor the tree has an arc from a
cyclic row to a noncyclic one. Independently of the packets, attach a Poisson
process of rate $1/(nh)$ on $(0,\infty)$ to every ordered pair. If $j$ is in
the prefix of $i$, a jump $i\to j$ costs the first point of its process. If
not, it costs this plus a positive shift.

\paragraph{Disagreement is decided by who moves.} Let $k_\pi$ be the number
of jumps in $\pi$. Then
\begin{equation}\label{eq:support}
 0\le\dist(\pi,\tau)-|S_\pi\triangle S_\tau|\le k_\pi+k_\tau .
\end{equation}
Indeed, if both plans move row $i$ but send it to different columns, at least
one of the two arcs is a jump, since $i$ has only one free arc. By \PI,
Theorem~P.1, for each fixed $A$ and with high probability,
\begin{equation}\label{eq:jumpcap}
 \text{every }\pi\text{ with }R_\pi\le Ad^3\text{ has }k_\pi\le C_AL,
 \quad\text{and there are at most }e^{C_AL}\text{ such plans}.
\end{equation}
Since $L=Q/h$ is much smaller than $Q$, the distance between two cheap plans
is, up to $o(Q)$, the number of rows moved by exactly one of them.

\paragraph{Small exceptions.} In this section $h$ and $L$ are independent
large parameters, with $Q=hL$. As in \PI, Section~11, we first discard one
event of probability $o(1)$ that depends only on $U$. We call an event a
\emph{small exception} if, given any remaining $U$, its probability is at
most $C(L^{-1/2}+h^{-1/2})$. The constant may depend on the fixed tolerances.
On a geometric grid of values $d\in[b_n,c_n]$ these bounds have sum
$O((nb_n^2)^{-1/2}+c_n^{1/2})\to0$. This is how statements at one scale
become uniform on windows. For example, the number of cyclic rows is at most
$eQ$ outside a small exception, for each fixed $e>0$.

\subsection{Repairing a family of paths}\label{sec:repair}
Later steps cut plans into pieces. The next lemma closes the pieces up again.
It controls the moved rows as well as the cost.

An \emph{open family} consists of vertex-disjoint directed cycles of
length at least two and simple directed paths on the rows. A path may
consist of a single row. Its
\emph{sites} are all rows it visits, its cost is the sum of $c_{ij}$ over its
arcs. A partial matching that misses $p$ pairs is an open family with $p$
paths, whose sites are the rows not matched to their own column. A
permutation $\pi$ is an open family without paths, with sites $S_\pi$.

\begin{lemma}[Repair]\label{lem:repair}
For all fixed $A,T,\eps>0$ there is $\eta>0$ such that the following holds
outside a small exception. Every open family with site set $S$, $|S|\le AQ$,
at most $AL$ jumps, at most $\eta L$ paths, and cost $C$ admits a permutation
$\pi$ with
\begin{equation}\label{eq:repair}
 nhR_\pi+\frac Th\,|S_\pi\triangle S|\ \le\ C+\eps L .
\end{equation}
\end{lemma}
If $C\le AL$, a large $T$ makes $|S_\pi\triangle S|$ smaller than any
prescribed multiple of $Q$, while $c_\pi\le C/L+\eps$. The lemma does not say
that a particular path can be closed up by itself.

\begin{proof}
Give row $i$ the reward $\rho_i/h$ for moving, where $\rho_i=T$ on $S$ and
$\rho_i=-T$ elsewhere. Let $V$ be the largest value of total reward minus
$nhR_\pi$ over permutations. At a maximizer
\[
 V=\frac Th|S|-\frac Th|S_\pi\triangle S|-nhR_\pi\ \le\ TAL,
\]
so it is enough to show $V\ge T|S|/h-C-\eps L$. By linear programming duality
there are $y_i\ge0$ and real $u_i$ with
\begin{equation}\label{eq:dual}
 \sum_iy_i=V,\qquad y_i\ge\frac{\rho_i}h-c_{ij}+u_j-u_i\quad(i\ne j).
\end{equation}

\emph{The potentials are bounded on most sites.} \PI, Lemma~11.2 says this
for duals that satisfy \eqref{eq:dual} with $\rho_i\ge1$ and have sum $O(L)$.
Our rewards are negative off $S$, so we compare with a second dual. Let
$(y^+,u^+)$ be optimal for the constant reward $(T+2)/h$. Its sum is $O_T(L)$
outside a small exception, by \PI, Lemma~11.3 applied with
$h/\sqrt{T+2}$ in place of $h$. The \emph{average} of the two duals satisfies
the inequalities with reward $(\rho_i+T+2)/(2h)\ge1/h$. (Their sum would
double the arc costs.) Now apply Lemma~11.2 to the second dual and to the
average. Removing the jumps and the cyclic rows cuts any family as in the
lemma into at most $(A+\eta)L$ paths of $f$. So, for each fixed $e>0$, there
is $W=W(A,T,e)$ such that both $u^+$ and $(u+u^+)/2$ stay in intervals of
length $W$ on all but $3eQ$ sites, cyclic ones included. Hence $u$ stays in an
interval of length $3W$ there. The statement in \PI{} holds for all duals at
once, so ours holds for all target sets $S$ at once.

\emph{Sum the inequalities along the family.} Trim each path to its first and
last site in this interval, and drop a path with no such site. Do not trim
cycles. At most $3eQ$ sites are lost. Around a cycle the potentials cancel.
Along a trimmed path they contribute at least $-3W$, and the last site has no
outgoing arc, which loses a reward $T/h$. Since the remaining $y_i$ and the
deleted costs are nonnegative,
\[
 V\ge\frac Th|S|-3TeL-C-p\Bigl(3W+\frac Th\Bigr),
\]
where $p\le\eta L$ is the number of paths. Choose $e$ with $3Te\le\eps/2$,
which fixes $W$, and then $\eta$ with $\eta(3W+T)\le\eps/2$.
\end{proof}

\subsection{The comparison}\label{sec:compare}
Fix a number $m$ of plans and a table $g:\{0,1\}^m\to\R$ with $g(0)=0$. The
table assigns a reward to each pattern of plans that move a given row. Put
\begin{equation}\label{eq:Vg}
 V_g=\max_{\pi_1,\dots,\pi_m}\Bigl\{\frac1h\sum_{v=1}^n
  g\bigl(\one_{v\in S_{\pi_1}},\dots,\one_{v\in S_{\pi_m}}\bigr)
  -nh\sum_{i=1}^mR_{\pi_i}\Bigr\}.
\end{equation}

\begin{lemma}[One graph for all families]\label{lem:graph}
Suppose that changing one bit changes $g$ by at most one. For every $r>0$
there are fixed $\Lambda,\tau$ and a random variable $Z_g(L)$, whose law
depends on $g,\Lambda,\tau,L$ but not on $n$ or $h$, such that
\[
 |V_g-Z_g(L)|\le rL\ \text{ outside a small exception},\qquad
 \Var Z_g(L)=O(L).
\]
The implied constant depends on $g,\Lambda,\tau$.
\end{lemma}
If single bits change $g$ by at most $G\ge1$, apply the lemma to $g/G$ with
$h/\sqrt G$ and $GL$ in place of $h$ and $L$. The value $V_g$ is $\sqrt G$
times the one for the new parameters. The variable $Z_g(L)$ will again be the
value of an optimization problem over $m$ open families, on a graph that is
drawn before the optimization. The rest of the section proves the lemma. We
call each of the $m$ families in such a problem a \emph{copy}.

\subsection{The sampled graph}\label{sec:sample}
\emph{Exploring the free moves.} We query rows in three waves. Wave $i$ has
$\lfloor\alpha_iL/\tau\rfloor$ \emph{bins} of $\lfloor\tau h\rfloor$ rows
each, with
\[
 \alpha_0=\Lambda^6,\qquad\alpha_1=100\Lambda,\qquad\alpha_2=10^4/\Lambda^4 .
\]
To query a row is to reveal its packet. The next row is $f$ of the current
one if that row is new. If it has been queried before, the exploration makes a
\emph{cut} and restarts. It also restarts at the beginning of each wave. A
restart reads \emph{attempts} from a stream of independent uniform labels
until it finds an unused one.

\emph{Attaching the jumps.} During a wave we do not look at the Poisson
processes out of its rows. When the wave is complete, consider their points
up to $\Lambda$, which we call \emph{proposals}. Their number $N_i$ is
Poisson with mean $\Lambda/h$ times the number of rows. Given $N_i$ they have
independent uniform sources in the wave, uniform costs in $[0,\Lambda]$ and
uniform destinations. For $i=0,1$ we may therefore read the destinations from
the stream. Assign the proposals to a uniformly random subset of the first
$R_i=\lfloor2\Lambda\alpha_iL\rfloor$ attempts of the next wave. (If
$N_i>R_i$, the surplus proposals keep fresh destinations.) The stream is
uniform for every choice of the subset. We can thus run all three waves first
and draw the numbers $N_i$ and the subsets afterwards.

\emph{The graph.} Its vertices are the queried rows, each with weight $1/h$.
Keep the free arcs $v\to f(v)$ except self-loops and arcs out of the last row of a wave. Keep a
proposal, at its cost, if its own attempt was used, was successful, and lies
in the prefix of its source. Do not move a rejected proposal to another
attempt.

On this graph choose $m$ open families. The value is the weighted sum of $g$,
minus the cost of the proposals, minus $\Lambda$ for every path in every copy.
Two copies may use the same arc. Each then pays for it. Let $V_{\Lambda,g}$ be
the maximum.

\begin{lemma}\label{lem:entryexit}
For every $r>0$ and all sufficiently large fixed $\Lambda$,
$|V_g-V_{\Lambda,g}|\le rL$ outside a small exception.
\end{lemma}
\begin{proof}
\emph{Budgets.} Take a maximizer of either problem and remove one copy. This
loses at most $1/h$ per site of the copy and saves its costs. So in a
maximizer every copy has nonnegative value for the reward $1/h$ per site. By
\PI, Lemma~11.3, outside a small exception every such copy has at most $AL$
jumps and $AQ$ sites, and in the sampled problem at most $AL/\Lambda$ paths.
Here $A$ does not depend on $\Lambda$.

\emph{From the matrix to the sample.} Take a maximizer of \eqref{eq:Vg}. Cut
every jump of cost above $\Lambda$. The saved cost pays for the new path.
Next cut cheap jumps out of cyclic rows, missing cheap jumps
\emph{from sampled rows}, and the free arc out of the last row of each
wave. A cheap jump from a sampled row is missing only if its attempt was unused or
rejected, if its destination was ineligible but still cost at most $\Lambda$,
or if it starts in the last wave. By \PI, Section~11.3 (``Counts of links and
exceptional edits''), these cuts cost at most
$\Lambda(3\zeta L+2\Lambda\alpha_2L+3)$ per copy, for any fixed $\zeta>0$. That
estimate counts all Poisson points, before any minimum or selection.

Now keep only the sampled noncyclic sites. This does not split a path. From a
kept site, every remaining arc leads to another sampled site or into the
cyclic set, and no remaining arc leaves the cyclic set. So the kept part of a
path is an interval, and a cycle is kept entirely or not at all. By \PI,
Lemma~11.1, for $\Lambda$ large at most $\gamma Q$ sites per copy are lost,
for any prescribed $\gamma$. The reward changes by at most $\gamma L$ per
copy, also where $g$ is negative.

\emph{From the sample to the matrix.} In a maximizer of the sampled problem
cut the proposals out of cyclic rows, at most $\zeta L$ per copy, and drop the
cyclic sites. The remaining arcs cost no more in the matrix than in the
sample. They form open families with at most $AL$ jumps and
$(A/\Lambda+\zeta)L$ paths. Apply Lemma~\ref{lem:repair} with $T=1$ to every
copy. The term $|S_\pi\triangle S|/h$ in \eqref{eq:repair} pays for the change
of the reward.

First choose the accuracy in Lemma~\ref{lem:repair} and $\gamma$ small
compared with $r/m$. This fixes $\eta$. Then choose $\Lambda$ large, so that
$A/\Lambda<\eta/2$, coverage holds, and
$\Lambda^2\alpha_2=10^4/\Lambda^2$ is small. Last choose $\zeta<\eta/2$ with
$\Lambda\zeta$ small.
\end{proof}

\subsection{What is revealed, and when}\label{sec:reveal}
It remains to remove $h$ from the sampled graph. We compare it with an
\emph{ideal graph} that is defined without reference to the matrix.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item Each bin has three vertices, of weights $\tau,0,0$. Free arcs run
through the vertices of a wave in order.
\item Order all bins chronologically across waves. Independently for each bin,
redirect its middle vertex's outgoing arc to the middle of an earlier
bin with probability $\frac43\tau^2/L$ per earlier bin. Otherwise keep the
original arc. These alternatives are disjoint; take $\tau$ small enough
that the cut probabilities sum to less than one. The third vertex of a cut
bin is a restart. The first vertex of a wave is also a restart. The restarts carry
independent \emph{marks} $v$, uniform on $[0,1]$.
\item For $i=0,1$ consider the first $R_i$ restarts of wave $i+1$, with empty
slots added if there are too few. Choose a uniformly random set of
$\lfloor\Lambda\alpha_iL\rfloor$ slots. A chosen empty slot uses up a draw
but gives no arrow. Each chosen restart receives one \emph{arrow}.
It comes from the middle vertex of an independent uniform bin of wave $i$ and
has an independent uniform cost in $[0,\Lambda]$ and an independent
\emph{position} $y$ of density $2y$ on $[0,1]$. The arrow is \emph{open} if
$v<y$.
\end{itemize}
Let $Z_g(L)$ be the maximum over $m$ open families on this graph, with the
same rules and the same charge $\Lambda$ per path.

In the sampled graph, the position is the relative length of the source's
prefix, and the mark is the relative rank of the restart label among the
unused labels. So $v<y$ is the ideal form of the test ``the destination lies in
the prefix of the source''. We call the actual proposals arrows as well. The two
graphs are drawn together in the order of Table~\ref{tab:order}. No plan is
mentioned until the last line.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}p{.56\linewidth}@{}}
\toprule
Step & Already known & Drawn now, for both graphs together\\
\midrule
1 & $U$, and both histories up to the first label of the current bin &
 The first cut, the path up to it, and a fresh restart mark if needed.
 Complete the bin before starting the next.\\
2 & Both complete histories, and the numbers $N_i$ &
 One random priority for each pair of matched slots. The arrows go to the
 slots of highest priority.\\
3 & All of the above & Source bin, cost and position of each arrow.\\
4 & All of the above & Nothing. An arrow is open if it passes its test.\\
5 & Both graphs & The $m$ plans are chosen.\\
\bottomrule
\end{tabular}\medskip
\caption{The order of revelation.}
\label{tab:order}
\end{table}

\paragraph{Step 1: cuts.} At the start of bin $i$ we know $U$, both histories
and all earlier marks. We also know the first label of the bin but not its
packet. Let $a_i$ be the conditional law of the first repeat in the actual
bin. Its possible values are the earlier bins, an internal repeat, and no
repeat. Let $b_i$ be the ideal law, which gives $\frac43\tau^2/L$ to each
earlier bin and zero to an internal repeat. Draw the two outcomes from a
maximal coupling. Then draw the actual path from its conditional law, up to
the image that causes the repeat, and stop. If the outcomes agree on a cut,
use one new uniform variable $v$ for both restarts. In the actual graph the
new label is the $v$-quantile of the unused labels. Its relative rank among
all labels differs from $v$ by $O_\Lambda(1/h+1/n)$. The rejected attempts are
drawn separately. With no used labels the first attempt is uniform.
With $0<b<n$ used labels, a word of $j$ rejections followed by a given
unused label has probability
\[
 \Bigl(\frac bn\Bigr)^j\Bigl(1-\frac bn\Bigr)\,b^{-j}\,\frac1{n-b}=n^{-j-1},
\]
as it should in a uniform stream. For every past the ideal outcome has its
prescribed law. Every ideal restart gets a fresh uniform mark, including
unmatched cuts and wave starts. Complete the actual bin by the ordinary
exploration rule, including any further repeats, before generating the
first label of the next bin.

The first estimate in the proof of \PI, Lemma~11.5 is that for every fixed
$\xi>0$, outside a small exception,
\begin{equation}\label{eq:tv}
 \sum_i\|a_i-b_i\|_{\rm TV}\le C_\Lambda\tau L+\xi L .
\end{equation}
This is a sum of conditional probabilities along the exploration. We do not
condition on the success of the coupling. The estimate marked $(*)$ there
turns \eqref{eq:tv} into a bound of the same form, plus $O(1)$, on the number
of cuts that must be edited, including additional repeats within one bin.

\paragraph{Step 2: slots.} One extra cut shifts all later restarts by one
place. If we matched slots by number, all later arrows would disagree. So give
each successful restart the name of the cut that caused it. Match slots with
the same name first, and then complete the matching between the two lists of
$R_i$ slots arbitrarily. Rejected attempts, unused attempts and empty slots
are placeholders. The matching depends on both histories. Only now give each
matched pair an independent uniform priority. Take the $N_i$ pairs of highest priority in the
actual graph (at most $R_i$) and the $\lfloor\Lambda\alpha_iL\rfloor$ pairs of
highest priority in the ideal graph. Given both histories, each subset is
uniform, whatever the matching was. If $a$ pairs lack a common name and the
subset sizes differ by $a'$, then at most $a'+2a$ chosen slots lack a chosen
partner with the same name.

\paragraph{Step 3: sources.} Paired arrows share the source bin and the cost.
Draw fresh attributes for unpaired proposals, even those to be discarded.
Within its bin the actual source is a uniform row. By averaging over bins, its
prefix fraction has nearly the density $2y$. Divide $[0,1]$ into intervals of
small length, couple the interval of the actual fraction with that of the
ideal position $y$ maximally, and then draw both conditionally. Use
independent draws for different arrows, even from the same bin. The second
estimate in the proof of \PI, Lemma~11.5 bounds the number of arrows on which
the source bins, costs or tests differ by the right side of \eqref{eq:tv},
with adjusted constants, plus $O(1)$. The test can differ on agreeing
intervals only if $v$ is close to $y$. This has small probability because $y$
has a bounded density before we condition on agreement.

\paragraph{Step 4: the tests are independent only after averaging.} We
describe the joint law of the open arrows, which is where dependence on the
actual matrix has to disappear.

\begin{lemma}\label{lem:twothirds}
In the ideal graph, condition on all cuts, chosen slots, source bins and
costs, but not on marks or positions. Then distinct arrows are open
independently, each with probability $2/3$.
\end{lemma}
\begin{proof}
In Step~1 each new ideal cut and mark have their product law given the entire
past of both graphs. By induction, all ideal cuts and marks have their product
law. In Step~2 the priorities are independent of both histories. So the ideal
subset is uniform and independent of the ideal cuts and marks. In Step~3 the
bins, costs and positions are fresh. Now integrate out the actual history.
What remains is a product law for ideal cuts, marks, subsets, bins, costs and
positions. Distinct arrows occupy distinct slots, hence they are tested
against distinct marks. For any $k$ of them,
\begin{equation}\label{eq:twothirds}
 \Pr\{\text{all $k$ are open}\}=\prod_{i=1}^k\int_0^1\Pr\{y_i>v\}\,dv
 =\Bigl(\int_0^1(1-v^2)\,dv\Bigr)^k=\Bigl(\frac23\Bigr)^k .\qedhere
\end{equation}
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 b/.style={draw=Ink,minimum width=1.2cm,minimum height=.62cm,inner sep=2pt},
 t/.style={draw=Ink,diamond,aspect=1.7,inner sep=1pt,fill=white},
 s/.style={draw=Ink,circle,inner sep=2pt,minimum size=.62cm},
 A/.style={->,Ocean,very thick},B/.style={->,Rust,very thick,dashed}]
 \begin{scope}
 \node at (2.6,1.55) {Two plans could use one arrow};
 \node[b] (x) at (0,0) {bin};
 \node[t] (q) at (2.6,0) {$v<y$?};
 \node[s] (r) at (5.1,0) {$v$};
 \draw[A] ([yshift=4pt]x.east)--node[above]{plan $A$}($(q.west)+(.17,.14)$);
 \draw[B] ([yshift=-4pt]x.east)--node[below]{plan $B$}($(q.west)+(.17,-.14)$);
 \draw[A] ($(q.east)+(-.17,.14)$)--([yshift=4pt]r.west);
 \draw[B] ($(q.east)+(-.17,-.14)$)--([yshift=-4pt]r.west);
 \node[align=center] at (2.6,-1.95) {one test: open for both with\\probability $2/3$; cost paid twice};
 \end{scope}
 \draw[Ink!40] (6.45,1.7)--(6.45,-2.35);
 \begin{scope}[xshift=8cm]
 \node at (2.6,1.55) {They could use distinct arrows};
 \node[b] (x1) at (-.35,.68) {bin}; \node[t] (q1) at (2.6,.68) {$v_1<y_1$?}; \node[s] (r1) at (5.1,.68) {$v_1$};
 \node[b] (x2) at (-.35,-.72) {bin}; \node[t] (q2) at (2.6,-.72) {$v_2<y_2$?}; \node[s] (r2) at (5.1,-.72) {$v_2$};
 \draw[A] (x1)--node[above,xshift=-3pt]{plan $A$}(q1); \draw[A] (q1)--(r1);
 \draw[B] (x2)--node[below,xshift=-3pt]{plan $B$}(q2); \draw[B] (q2)--(r2);
 \node[align=center] at (2.6,-1.95) {two tests: both open with\\probability $(2/3)^2$, marks averaged};
 \end{scope}
\end{tikzpicture}
\caption{The test belongs to the arrow, not to the plan. Probabilities
are for candidate arrows, before selecting either plan. Conditional on a
mark $v$, the opening probability is $1-v^2$, for instance $3/4$ at
$v=1/2$. Averaging over the mark gives $2/3$.}
\label{fig:slot}
\end{figure}

Figure~\ref{fig:slot} shows the two cases. Three uses of randomness would be
wrong here.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Reusing an arrow.} Two plans that use the same arrow use the same
slot and the same mark. They do not get two chances. There is one test, and both
plans see its outcome. The probability in \eqref{eq:twothirds} is $2/3$, not
$4/9$.
\item \emph{Keeping the actual history.} A restart label gives information
about its coupled mark. Given the marks alone, one test passes with
probability $1-v^2$, and two distinct tests pass with probability
$(1-v_1^2)(1-v_2^2)$. The actual history is needed to bound the number of
mistakes in Steps 1--3, and it is discarded only afterwards, to identify the
law of the ideal graph.
\item \emph{Conditioning on a successful coupling, or on being selected.}
Agreement can bias the tests. An arrow selected for a plan is open by
definition.
\end{itemize}
The comparison below therefore edits the two graphs before any plan is
selected, and it charges for every mistake.

\subsection{The two graphs have nearly the same value}\label{sec:erase}

\begin{lemma}\label{lem:erase}
For fixed $\Lambda$ and $r>0$ there is a fixed $\tau>0$ such that
$|V_{\Lambda,g}-Z_g(L)|\le rL$ outside a small exception. Moreover
$\Var Z_g(L)=O(L)$.
\end{lemma}
\begin{proof}
\emph{Editing.} Call the source of a cut, the target of a cut and the source
of an arrow \emph{incidences} of the bins that contain them. A restart belongs
to the cut that caused it. We count incidences before testing the arrows. By
the paragraph ``Locations inside a bin'' in the proof of \PI, Lemma~11.5, all
but $O_\Lambda(\tau+\xi)L+o(L)$ incidences lie in bins with only one
incidence, away from the first and last row, and agree in the two graphs.
Delete the others from both graphs. When a cut is deleted, restore the next
step of the wave, and delete the arrow into the corresponding restart, if there
is one. Also delete arrows into the first vertex of a wave. Never reassign an
arrow. Deleting an arc changes either maximum by at most $m\Lambda$, because
each copy that uses it can be cut there for a charge $\Lambda$. Adding an arc
is the reverse operation. These edits do not depend on the plans.

\emph{Filling pieces.} After the edits a bin with an incidence splits into the
part before its special vertex, that vertex, and the part after it. A bin
without incidences is a single piece. Inside a piece, each step is the only
way out of one vertex and the only way into the next. So if a copy occupies
part of a piece, we can let it occupy the whole piece. This extends or joins
paths, or closes a cycle, and never creates a path. If $g$ is monotone, filling
only helps. In general, a partly occupied piece contains an endpoint of a path.
An optimal solution has $O_{\Lambda,m}(L)$ paths, because its value is
nonnegative, its costs are nonnegative, and the total available reward is
$O_{\Lambda,m}(L)$. So filling costs at most $O_{\Lambda,m}(\tau L)$.

Now contract every piece to a point. The two contracted graphs coincide.
Before rounding, each allocation of weights in a bin is nonnegative
with mass at most $\tau$. Their total absolute difference is therefore
at most $2\tau$ per incident bin, and there are $O_\Lambda(L)$ such
bins. Multiplying by $\max |g|$ bounds the effect on the value.
Rounding costs a further $O(L/h)$ with a constant depending on
$\Lambda,\tau$. Choose $\tau$ and then $\xi$ small.

\emph{Variance.} Given the cuts, the ideal graph is a function of independent
priorities, bins, costs, and passes. By Lemma~\ref{lem:twothirds} the passes
are independent coins. Changing one of these variables changes a bounded
number of arcs. For the conditional mean, change one cut. This alters a
bounded number of free arcs and slot names, and the subsets can be matched as
in Step~2. So both the value given the cuts and its conditional mean are
functions of $O(L)$ independent variables with bounded differences. Their
variances are $O(L)$, and the law of total variance finishes the proof.
\end{proof}

Lemmas~\ref{lem:entryexit} and~\ref{lem:erase} prove Lemma~\ref{lem:graph}.

\section{Pricing quota and disagreement}\label{sec:prices}

We now find the least average cost of $m$ plans with a prescribed average
quota and a prescribed average pair distance. Prices make this a linear
problem. The answer is a function $C_m(r,z)$ defined on one infinite tree.
Section~\ref{sec:recover} will show that the same function governs plans that
satisfy the constraints individually.

\subsection{One number per row}\label{sec:score}
Suppose that $j$ of the $m$ plans move row $v$. Then $j(m-j)$ of the
$m(m-1)/2$ pairs disagree about whether $v$ moves. The fraction is
$\phi_m(j/m)$, where $\phi_m$ is the piecewise linear function on $[0,1]$ with
\begin{equation}\label{eq:phi}
 \phi_m\Bigl(\frac jm\Bigr)=\frac{2j(m-j)}{m(m-1)}\quad(0\le j\le m),
 \qquad \phi_\infty(p)=2p(1-p).
\end{equation}
Figure~\ref{fig:phi} shows these functions. Each is concave with Lipschitz
constant at most two, and $\phi_2(p)=2\min(p,1-p)$. The function
$\phi_\infty$ is the disagreement probability for two independent draws.
For $2\le m<\infty$,
\begin{equation}\label{eq:sandwich}
 \phi_\infty\le\phi_m\le\frac m{m-1}\,\phi_\infty .
\end{equation}
For the lower bound let $Y$ be binomial with parameters $m,p$. By Jensen's
inequality $\phi_m(p)\ge\E\phi_m(Y/m)=2p(1-p)$. The upper bound holds with
equality at the knots, and a chord of a concave function lies below it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.2cm,y=2.9cm,font=\small,>=Stealth]
 \draw[->,Ink] (0,0)--(1.09,0) node[right,align=left] {fraction $p$ of plans\\that move the row};
 \draw[->,Ink] (0,0)--(0,1.13);
 \foreach \y/\l in {.5/{\frac12},1/1} \draw[Ink] (-.012,\y)--(.012,\y) node[left=5pt] {$\l$};
 \foreach \x/\l in {.3333/{\frac13},.5/{\frac12},.6667/{\frac23},1/1}
   \draw[Ink] (\x,-.025)--(\x,.025) node[below=6pt] {$\l$};
 \draw[Ink,thick] (0,0)--(.5,1)--(1,0);
 \draw[Rust,thick,dash pattern=on 5pt off 2.5pt] (0,0)--(.33333,.66667)--(.66667,.66667)--(1,0);
 \draw[Ocean,very thick,domain=0:1,samples=61] plot (\x,{2*\x*(1-\x)});
 \foreach \p/\q in {.5/1} \fill[Ink] (\p,\q) circle (1.7pt);
 \foreach \p/\q in {.33333/.66667,.66667/.66667} \fill[Rust] (\p,\q) circle (1.7pt);
 \node[anchor=west] at (.53,1.0) {$\phi_2$: a pair};
 \node[anchor=west] at (.70,.72) {$\phi_3$: three plans};
 \node at (.5,.25) {$\phi_\infty=2p(1-p)$};
\end{tikzpicture}
\caption{Average disagreement of a pair about a row, as a function of the
fraction of plans that move the row. A polygon with $m-1$ interior corners
becomes a parabola as $m\to\infty$. The mean height of the interior corners is
$(m+1)/(3(m-1))$, from $1$ for a pair down to $\frac13$.}
\label{fig:phi}
\end{figure}

For $m$ plans let $p_v$ be the fraction of plans that move row $v$, and write
\[
 \bar r=\frac1Q\sum_vp_v,\qquad
 \Phi_m=\frac1Q\sum_v\phi_m(p_v),\qquad
 \bar c=\frac1m\sum_ic_{\pi_i} .
\]
Then $\bar r$ is the average of $r_{\pi_i}$, and $\Phi_m$ is the average of
$|S_{\pi_i}\triangle S_{\pi_j}|/Q$ over pairs $i<j$. We have
$0\le\Phi_m\le2\bar r$. For prices $a,b\ge0$ set
\begin{equation}\label{eq:price}
 P_{n,d,m}(a,b)=\max_{\pi_1,\dots,\pi_m}\bigl(a\bar r+b\Phi_m-\bar c\bigr),
\end{equation}
where repetitions are allowed.

\subsection{Whole plans or fractions}\label{sec:flow}
Let $X=(X_{ij})$ be a doubly stochastic matrix. Put $p_v=1-X_{vv}$ and
$\bar c(X)=d^{-3}(\sum X_{ij}Y_{ij}-\sum Y_{ii})$, and define $\bar r,\Phi_m$
from $p_v$ as above.

\begin{lemma}\label{lem:flow}
For $2\le m<\infty$, $P_{n,d,m}(a,b)$ is also the maximum of
$a\bar r+b\Phi_m-\bar c$ over doubly stochastic matrices.
\end{lemma}
\begin{proof}
The average of $m$ permutation matrices is doubly stochastic, so the second
maximum is at least as large. For the converse, send $m$ units from every row
and into every column of the complete bipartite graph. The reward is a concave
piecewise linear function of the number of units on each diagonal arc, with
breaks at integers. Replace the diagonal arc by $m$ parallel arcs of capacity
one whose costs are its successive marginal costs. These increase, so an
optimal flow fills them in order. A minimum-cost flow with integer supplies
and capacities has an integer optimizer. By Hall's theorem an integer flow
with $m$ units at each row and column is a sum of $m$ permutation matrices.
\end{proof}

For $m=\infty$ we define $P_{n,d,\infty}(a,b)$ as this maximum over doubly
stochastic matrices. By Birkhoff's theorem it is a problem about probability
laws on plans. By \eqref{eq:sandwich} it is the limit of $P_{n,d,m}$ on every
matrix.

\subsection{The tree at a fixed scale}\label{sec:tree}
At a fixed quota fraction the limit is an optimization problem on the Poisson
weighted infinite tree. The length scale here is $w=nY_{ij}$.
The children of each vertex have distances to it that
form a rate-one Poisson process on $(0,\infty)$, independently over vertices.
Rows and columns alternate, and the root is either with probability $1/2$. An
extra random structure on the tree is \emph{invariant} if, for every
nonnegative function of a marked edge, the expected sum over edges at the root
does not change when the two endpoints are exchanged.

Let $M^0$ be the invariant minimum matching on this tree, the limit of
$\sigma$ \cite[Section~9]{I}. An invariant \emph{fractional matching} $X$ gives
each edge a load in $[0,1]$, with loads at each vertex summing to one. Write
$p_o$ for one minus the load on the $M^0$-edge at the root and
\[
 \mathcal C(X)=\E\sum_{v\sim o}w_{ov}X_{ov}-\zeta(2)\ \ge0
\]
for its excess length, where $\zeta(2)$ is the mean length of the $M^0$-edge.
For $t>0$ put
\begin{equation}\label{eq:treeprice}
 P^t_m(a,b)=\sup_X\Bigl\{\frac{\E[a\,p_o+b\,\phi_m(p_o)]}t
   -\frac{\mathcal C(X)}{t^3}\Bigr\}.
\end{equation}

\begin{lemma}\label{lem:fixedscale}
Let $2\le m<\infty$. If $d_n\to t>0$, then $P_{n,d_n,m}(a,b)\to P^t_m(a,b)$
in probability for all $a,b\ge0$.
\end{lemma}
\begin{proof}
Both $d^3P_{n,d,m}$ and $t^3P^t_m$ are convex functions of the square of the
scale, so it is enough to treat $d_n=t$.

\emph{Upper bound.} Doing nothing has value zero. So an optimal family
satisfies $\bar c\le a\bar r+b\Phi_m\le(a+2b)/t$. Suppose that with probability
bounded below, along a subsequence, $P_{n,t,m}$ exceeds $P^t_m$ by a fixed
amount. Condition on this event. Choose a random root and record its
neighborhood together with $\sigma$ and all $m$ matchings. The empirical law of
the neighborhoods with $\sigma$ converges in probability to the tree with $M^0$
\cite[Section~9]{I}, so the conditioning does not change its limit. The cost
bound makes the chance that a selected partner is at distance more than $R$ at
most $O(1/R)$. We can thus take a limit in which all $m$ matchings are perfect
and jointly invariant, as in \PI, proof of Theorem~9.3. Their average is a
fractional matching. The rewards converge, and the cost can only drop in the
limit. This contradicts the definition of $P^t_m$.

\emph{Lower bound.} Fix a fractional matching $X$ with $\mathcal C(X)<\infty$.
Split its load on each edge into $m$ ordered slots of capacity $1/m$. On an
$M^0$-edge the slots carry the marginal rewards, as in the proof of
Lemma~\ref{lem:flow}. A slot then has cost $w$ plus a bounded term. Adding a
constant to all slots makes every cost nonnegative and does not change the
problem, since the total load is fixed. We approximate $X$ by a rule that can
be applied to the finite graph.

First delete edges longer than a cutoff. Next replace each slot load by its
conditional expectation given the observable tree, that is, the lengths and
$M^0$ seen from both endpoints. This preserves capacities. It also preserves
the vertex constraints and the expected cost up to the truncation: test
against a function of the neighborhood of one endpoint, and use invariance for
the other endpoint. This is the primal projection in \PI, proof of Lemma~9.2.
Then approximate by bounded functions of finite neighborhoods, symmetric in
the two endpoints. By \PI, Lemma~8.2 their averages converge on the finite
graph. Reduce the loads at overloaded vertices. We get a fractional partial
matching of total load at least $(1-\eps)n$ whose total slot cost exceeds that of
$X$ by at most $\eps n$. Integer flow, now with total mass
$\lfloor(1-\eps)mn\rfloor$, does at least as well. It gives $m$ partial matchings
that miss at most $\eps mn+1$ rows each. To see
that $m$ colors suffice, add dummy arcs until every degree is $m$, decompose,
and erase the dummies. By \PI, Lemma~8.1 the partial matchings can be
completed with a change in reward and cost that tends to zero with $\eps$.
\end{proof}

\subsection{From a fixed scale to a moving one}\label{sec:moving}
The matrix has a quota fraction $d\to0$, while \eqref{eq:treeprice} describes a
fixed fraction $t$. Lemma~\ref{lem:graph} connects them because its comparison
variable depends on $L=nd^2$ only. Two matrices with the same $L$, one with
tiny $d$ and one with a fixed small $t$, are compared with the same graph.

\begin{proposition}\label{prop:price}
For $2\le m\le\infty$ and $a,b\ge0$ the limit
$P_m(a,b)=\lim_{t\downarrow0}P^t_m(a,b)$ exists and is finite. Uniformly for
$(a,b)$ in compact sets, $P_{n,d,m}(a,b)\to P_m(a,b)$ uniformly on windows.
\end{proposition}
\begin{proof}
\emph{A common value at equal $L$.} Let $m<\infty$. The reward
$g(j)=aj+mb\,\phi_m(j/m)$, for a row moved by $j$ copies, gives
$V_g=mL\,P_{n,d,m}(a,b)$. Fix $\eps>0$. By Lemma~\ref{lem:graph} and
Chebyshev's inequality there is a deterministic function $\psi_\eps(L)$ with
\[
 |P_{n,d,m}(a,b)-\psi_\eps(L)|\le\eps\quad\text{outside a small exception.}
\]
At this point we do not know whether $\psi_\eps(L)$ converges. Take a small
fixed $t>0$ and any large $L$. Choose $n'=\lceil L/t^2\rceil$ and
$d'=(L/n')^{1/2}$. Then $n'd'^2=L$, and $d'\to t$ as $L\to\infty$. For this
matrix the exceptional probability is at most $1/4$ if $t$ is small and $L$
large. By Lemma~\ref{lem:fixedscale} its price is also within $\eps$ of
$P^t_m$ with probability at least $1/2$. Both events can occur together, so
\[
 \limsup_{L\to\infty}|P^t_m(a,b)-\psi_\eps(L)|\le2\eps
 \qquad\text{for all small }t .
\]
Two values of $t$ can be compared through the same $\psi_\eps(L)$. Hence
$P^t_m$ is Cauchy as $t\downarrow0$, and $P_{n,d,m}$ is within $5\eps$ of its
limit $P_m$ outside a small exception.

\emph{Uniformity.} Sum the exceptions over a geometric grid of $d$. Between
grid points use that $d^3P_{n,d,m}(a,b)$ is nondecreasing in $d$. For
uniformity in the prices we bound $\bar r$ at an optimal family. By \PI,
Theorem~1.1, for each fixed $q>0$, uniformly on windows,
\begin{equation}\label{eq:scalarprice}
 \max_\pi\bigl(q\,r_\pi-c_\pi\bigr)\ \longrightarrow\
 P_1(q):=\max_{r\ge0}(qr-\kappa r^3)=\frac{2q^{3/2}}{3\sqrt{3\kappa}}
\end{equation}
in probability. An optimal family has
$\bar c\le a\bar r+b\Phi_m\le(a+2b)\bar r$. Take $q=a+2b+1$. Then
\begin{equation}\label{eq:radius}
 \bar r\ \le\ q\bar r-\bar c\ \le\ P_1(q)+1
\end{equation}
with high probability, and $\Phi_m\le2\bar r$. So the functions $P_{n,d,m}$ are
uniformly Lipschitz on compact sets of prices, and a finite net suffices.

\emph{The infinite family.} By \eqref{eq:sandwich} and \eqref{eq:radius},
$0\le P_{n,d,m}-P_{n,d,\infty}\le b\,\Phi_\infty/(m-1)\le C_{a,b}/(m-1)$ with
high probability. Hence $P_{n,d,\infty}$ converges to $P_\infty=\lim_mP_m$. The
same two bounds hold for \eqref{eq:treeprice}, with the scalar bound of \PI,
Theorem~1.3 on the tree, so $P_\infty$ is also the limit of $P^t_\infty$.
\end{proof}

\subsection{Average costs}\label{sec:conjugate}
Let $B_{n,d,m}(r,z)$ be the minimum of $\bar c(X)$ over doubly stochastic
matrices $X$ with $\bar r\ge r$ and $\Phi_m\ge z$. For finite $m$ this is the
same as the least average cost of a random $m$-tuple of plans whose expected
$\bar r$ and $\Phi_m$ are at least $r$ and $z$, because both problems have the
price function $P_{n,d,m}$. Define
\begin{equation}\label{eq:Cm}
 C_m(r,z)=\sup_{a,b\ge0}\{ar+bz-P_m(a,b)\},\qquad
 \Gamma_m(z)=C_m(1,z)-\kappa\qquad(2\le m\le\infty).
\end{equation}

\begin{proposition}\label{prop:relaxed}
Uniformly for $(r,z)$ in compact subsets of $[0,\infty)^2$,
$B_{n,d,m}(r,z)\to C_m(r,z)$ uniformly on windows. The function $C_m$ is
finite, continuous, convex and nondecreasing in both variables. Moreover
\begin{gather}
 C_m(\theta r,\theta z)=\theta^3C_m(r,z)\quad(\theta>0),\qquad
 C_m(r,0)=\kappa r^3,\qquad
 C_m(r,z)\ge\kappa\max(r,z/2)^3,\label{eq:Cprops}\\
 C_\infty\bigl(r,(1-\tfrac1m)z\bigr)\le C_m(r,z)\le C_\infty(r,z),
 \qquad C_\infty(r,z)\le C_2(r,2z).\label{eq:Ccompare}
\end{gather}
\end{proposition}
\begin{proof}
The set of triples $(\rho_1,\rho_2,\rho_3)$ with $\rho_1\le\bar r(X)$,
$\rho_2\le\Phi_m(X)$, $\rho_3\ge\bar c(X)$ for some $X$ is closed and convex.
Separation from this set gives
$B_{n,d,m}(r,z)=\sup_{a,b\ge0}\{ar+bz-P_{n,d,m}(a,b)\}$, provided some $X$
satisfies both constraints strictly. Let $\theta=\lfloor m/2\rfloor/m$, or
$1/2$ if $m=\infty$, and mix the identity with weight $1-\theta$ and the
winner at quota $qd$ with weight $\theta$. For a fixed large $q$ this has
$\bar r\ge r+1$ and $\Phi_m\ge z+1$, and by \PI, Theorem~1.1 its cost is at
most a constant $c_*$. Therefore $P_{n,d,m}(a,b)\ge a(r+1)+b(z+1)-c_*$. Since
the supremum is nonnegative, we may restrict it to $a+b\le c_*$. On this
compact set Proposition~\ref{prop:price} gives the convergence.

As a supremum of affine functions with bounded slopes $a,b\ge0$, $C_m$ is
convex, continuous and nondecreasing. Homogeneity follows by using
$\theta d$ in place of $d$. For the lower bound in \eqref{eq:Cprops} use
$\bar c\ge q\bar r-\max_\pi(qr_\pi-c_\pi)$, $\bar r\ge\max(r,z/2)$ and the best
$q$. Repeating one quota winner gives $C_m(r,0)\le\kappa r^3$. Finally
\eqref{eq:Ccompare} follows from \eqref{eq:sandwich} and from
$\phi_\infty\ge\frac12\phi_2$.
\end{proof}

\section{From averages to individual plans}\label{sec:recover}

Averages can hide a bad plan. If one plan moves many rows and another moves
few, the average quota may be met while one plan breaks the rule. This section
rearranges a family so that every member meets every constraint, at almost no
extra cost.

\begin{theorem}[Individual constraints]\label{thm:individual}
Let $2\le m<\infty$, $r>0$ and $z>0$. The least number $c$ for which there are
$m$ plans with
\[
 c_{\pi_i}\le c\quad\text{and}\quad r_{\pi_i}\ge r\quad\text{for all }i,\qquad
 \dist(\pi_i,\pi_j)\ge znd\quad\text{for all }i<j
\]
converges to $C_m(r,z)$, uniformly on windows. Requiring distances strictly
greater than $znd$ gives the same limit. At $z=0$ this holds with
$C_m(r,0)=\kappa r^3$, also when the plans must be distinct.
\end{theorem}

In particular $\Gamma_{n,m}(d,z)\to\Gamma_m(z)$ uniformly on windows, since
$F_n(d)/d^3\to\kappa$.

\subsection{Why whole circuits do not suffice}\label{sec:circuits}
Overlay two plans. The rows on which they differ form circuits that alternate
between arcs of the two plans. Exchanging the plans along one circuit gives two
new plans. This looks like a way to balance their costs, but the circuits may
be too long.

Here is an example with eight rows. Both plans exchange rows 1 and 2, at cost 1
per arc. The first plan leaves rows 3 to 8 in place and costs 2. The second
moves them around a six-cycle, at cost 2 per arc, and costs 14. The two plans
differ along a single circuit. Exchanging it only swaps the names of the
plans. The mean cost 8 cannot be reached. If we cut the circuit in two halves,
each new plan costs $2+6=8$, but in each of them one column is used twice and
one not at all (Figure~\ref{fig:cut}). We delete one arc and repair the
resulting partial matching with Lemma~\ref{lem:repair}. In a large matrix the
circuits have up to $O(Q)$ rows, while repairs are cheap as long as there are
few of them compared with $L=Q/h$. So blocks of a large constant times $h$ rows
are short enough to balance and long enough to repair.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=1cm,y=1cm,
 v/.style={circle,draw=Ink,inner sep=1pt,minimum size=5.4mm},
 new/.style={->,Ocean,very thick}, old/.style={->,Rust,thick,densely dashed}]
 \begin{scope}
  \node at (0,2.55) {Second plan: 14};
  \foreach \i/\a in {3/120,4/60,5/0,6/-60,7/-120,8/180} \node[v] (a\i) at (\a:1.35) {\i};
  \foreach \i/\j in {3/4,4/5,5/6,6/7,7/8,8/3} \draw[new] (a\i)--(a\j);
  \node[align=center] at (0,-2.2) {six arcs of cost 2,\\one circuit};
 \end{scope}
 \begin{scope}[xshift=5.1cm]
  \node at (0,2.55) {New plan $A$: 8};
  \foreach \i/\a in {3/120,4/60,5/0,6/-60,7/-120,8/180} \node[v] (b\i) at (\a:1.35) {\i};
  \foreach \i/\j in {3/4,4/5,5/6} \draw[new] (b\i)--(b\j);
  \foreach \i/\a in {6/-60,7/-120,8/180}
    \draw[old] (b\i) to[out=\a+38,in=\a-38,looseness=6] (b\i);
  \node[align=center] at (0,-2.55) {column 6 twice,\\column 3 unused};
 \end{scope}
 \begin{scope}[xshift=10.2cm]
  \node at (0,2.55) {New plan $B$: 8};
  \foreach \i/\a in {3/120,4/60,5/0,6/-60,7/-120,8/180} \node[v] (c\i) at (\a:1.35) {\i};
  \foreach \i/\j in {6/7,7/8,8/3} \draw[new] (c\i)--(c\j);
  \foreach \i/\a in {3/120,4/60,5/0}
    \draw[old] (c\i) to[out=\a+38,in=\a-38,looseness=6] (c\i);
  \node[align=center] at (0,-2.55) {column 3 twice,\\column 6 unused};
 \end{scope}
\end{tikzpicture}
\caption{Cutting one circuit. An arrow from $i$ to $j$ gives job $j$ to worker
$i$. A dashed loop keeps the original job and costs nothing. Rows 1 and 2 trade
in all plans, at cost 2, and are not drawn. Each new plan has one conflict
before the repair.}
\label{fig:cut}
\end{figure}

\subsection{Cutting circuits}\label{sec:cutting}
We use one rule in two ways. Let two finite multigraphs on rows and columns,
one red and one blue, have equal degrees at every vertex and no arc in common.
Pair red with blue arcs at every vertex. This decomposes their union into
closed alternating circuits. Consider the visits of the circuits to rows, and
let $N$ be their number. Each visit owns one red and one blue arc. Let
$B=\lceil\omega h\rceil$ with a large constant $\omega$. Cut every circuit with
more than $B$ row visits into consecutive blocks of $B$ visits and at most one
shorter block. Leave shorter circuits whole, as single blocks. This makes at
most $2N/B$ cuts, all at columns.

Now choose one color for each block and keep the arcs of that color. The row
degrees are correct. A column degree can be wrong only at a cut between two
blocks of different colors. Delete one arc for each excess. The number of
missing pairs is at most the number of cuts. If $N=O(Q)$, this is
$O(Q/(\omega h))=O(L/\omega)$, as small a multiple of $L$ as we like.

\begin{lemma}[Mixing two families]\label{lem:mix}
Fix $m$, $A$, $\eps>0$ and $\theta\in[0,1]$. Outside a small exception and the
event that \eqref{eq:jumpcap} fails, the following holds for any two $m$-tuples of
plans with all $c_\pi,r_\pi\le A$. If they have averages $(\bar r',\Phi_m',\bar c')$ and
$(\bar r'',\Phi_m'',\bar c'')$, there is an $m$-tuple with
\[
 \bar r\ge\theta\bar r'+(1-\theta)\bar r''-\eps,\qquad
 \Phi_m\ge\theta\Phi_m'+(1-\theta)\Phi_m''-\eps,\qquad
 \bar c\le\theta\bar c'+(1-\theta)\bar c''+\eps .
\]
\end{lemma}
\begin{proof}
Add up the $m$ permutation matrices in each tuple. Represent the diagonal
entry of row $v$ by ordered slots $1,\dots,m$, of which the first $m(1-p_v)$ are
used. Cancel common arcs, including common slots. The rest is a red and a blue
multigraph with equal degrees and with $N\le2m^2AQ$ row visits, because rows
that nobody moves cancel completely.

Cut the circuits, and color each block red with probability $\theta$,
independently. The number of moves and the sum of slot rewards are additive
over row visits. Here slot $s$ has the reward
$\phi_m(1-\frac sm)-\phi_m(1-\frac{s-1}m)$, which does not increase with $s$. So
the sum of slot rewards of the used slots is at most $\sum_v\phi_m(p_v)$, with
equality in the two given tuples. Both statistics have the right expected
value. A block changes them by $O(B)$, so the sum of squared ranges is
$O(BN)=O(\omega hQ)$. By Hoeffding's inequality both are within $\eps Q/8$ of
their means except with probability $O(e^{-cL})$, where $c$ depends on
$\omega,\eps$. The total chart cost is a nonnegative random variable with mean
at most $mAL$. By Markov's inequality it is at most its mean plus $\eps mL/2$
with probability at least $c'=c'(A,\eps)>0$. So some coloring achieves all
three.

Delete the excess arcs, add dummy arcs to restore degree $m$, decompose into
$m$ matchings and erase the dummies. The matchings have $O(Q)$ sites in total
and $O(L)$ jumps by \eqref{eq:jumpcap}. They miss $O(L/\omega)$ pairs. Apply
Lemma~\ref{lem:repair} to each. For large $T$ and then large $\omega$ the total
cost rises by at most $\eps mL/2$, and the moved sets change by at most
$\eps Q/8$ in total. A change of the moved sets by $x$ rows changes
$\sum_v\phi_m(p_v)$ by at most $2x/m$.
\end{proof}

\subsection{Balancing two plans}\label{sec:balance}
Next we exchange blocks between two plans of one family. A single choice must
balance both costs, both quotas, and the distances to all other plans.

\begin{lemma}[Balancing]\label{lem:balance}
Fix $m$, $A$, $\eps>0$. Outside a small exception and the event that
\eqref{eq:jumpcap} fails, the following holds for all plans
$\pi_1,\dots,\pi_m$ with $c_{\pi_i},r_{\pi_i}\le A$. There are plans
$\pi_1',\pi_2'$ such that, with $\delta(\pi,\tau)=|S_\pi\triangle S_\tau|/Q$ and
for $i=1,2$ and $k=3,\dots,m$,
\begin{gather*}
 c_{\pi_i'}\le\tfrac12(c_{\pi_1}+c_{\pi_2})+\eps,\qquad
 \bigl|r_{\pi_i'}-\tfrac12(r_{\pi_1}+r_{\pi_2})\bigr|\le\eps,\\
 \bigl|\delta(\pi_i',\pi_k)-\tfrac12(\delta(\pi_1,\pi_k)+\delta(\pi_2,\pi_k))
 \bigr|\le\eps,\qquad
 |\delta(\pi_1',\pi_2')-\delta(\pi_1,\pi_2)|\le\eps .
\end{gather*}
\end{lemma}
\begin{proof}
Cut the circuits of $\pi_1$ and $\pi_2$ as in Section~\ref{sec:cutting}. There
are $N\le2AQ$ row visits, one for each row where the plans differ. If $N=0$,
keep both plans. Otherwise assign to
each block a sign. For sign $+$ the first new plan takes the arcs of $\pi_1$ in
the block and the second those of $\pi_2$. For sign $-$ it is the reverse.

\emph{Quotas and distances.} There are $m-1$ statistics to balance: the
difference of the two quotas, and for each $k\ge3$ the difference of the two
distances to $\pi_k$. Each is a sum over row visits of terms in $[-1,1]$. Let
$s_\beta\in\R^{m-1}$ be the contribution of block $\beta$ when its sign is $+$.
If $\beta$ has $|\beta|$ visits, then
$\|s_\beta\|^2\le(m-1)|\beta|^2\le(m-1)B|\beta|$. Choose the signs one block
after another so that each new term has nonpositive inner product with the
partial sum so far. Every partial signed sum then has norm at most
\begin{equation}\label{eq:greedy}
 \Bigl(\sum_\beta\|s_\beta\|^2\Bigr)^{1/2}\le\sqrt{(m-1)BN}=o(Q),
\end{equation}
because $BN/Q^2=O(\omega h/Q)=O(\omega/L)$.

\emph{Costs.} Let $\Delta$ be the chart cost of the first new plan minus that
of the second. If all signs are reversed, $\Delta$ becomes $-\Delta$. Go
through the row visits in order, block by block, and reverse them one at a
time. At some visit $v$ the difference passes from one sign to the other, or
is zero. If it is zero, stop there. Otherwise let $x$ and $y$ be the costs of
the two arcs owned by $v$, and let $E_1,E_2$ be the costs of the two new plans
without these arcs. Before and after the reversal of $v$ the differences
$E_1-E_2\pm(x-y)$ have opposite signs. So $|E_1-E_2|\le|x-y|$, and
\[
 \max(E_1,E_2)=\frac{E_1+E_2+|E_1-E_2|}2\le\frac{E_1+E_2+x+y}2 .
\]
The right side is half the total cost of $\pi_1$ and $\pi_2$. We therefore
erase the arcs of $v$ in both new plans, and each costs at most the mean.

Reversing a prefix changes the signed sums in \eqref{eq:greedy} by at most
twice a partial sum, where one block may be incomplete. With the erased visit
the statistics still have norm at most
$3\sqrt{(m-1)BN}+4\sqrt{m-1}\,B=o(Q)$. The distance between the two new plans
does not depend on signs.

\emph{Repair.} Reversing part of a block creates at most two more places where
the coloring changes, and one row visit was erased. So each new plan is a
partial matching with at most $2N/B+3=O(L/\omega)$ missing pairs, $O(Q)$ sites,
$O(L)$ jumps, and cost at most $AL$. Apply Lemma~\ref{lem:repair} with $T$
large, and choose $\omega$ large.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:individual}}\label{sec:recoverproof}
\emph{Lower bound.} Suppose that $m$ plans satisfy the constraints with
$c_{\pi_i}\le c$ for a fixed $c$. By \eqref{eq:jumpcap} and
\eqref{eq:support}, $|S_{\pi_i}\triangle S_{\pi_j}|\ge zQ-O(L)$. Hence
$\bar r\ge r$, $\Phi_m\ge z-O(1/h)$ and
$\max_ic_{\pi_i}\ge\bar c\ge B_{n,d,m}(r,z-O(1/h))$, which tends to
$C_m(r,z)$.

\emph{Upper bound.} Fix a small $\eps>0$.

\emph{Step 1: a few bounded families.} Consider the least average cost of a
random $m$-tuple with expected averages at least $(r+\eps,z+\eps)$. This is a
finite linear program with two constraints besides normalization. So an optimal
law has at most three atoms. All atoms maximize \eqref{eq:price} for the same
prices $a,b$, which are bounded by the proof of
Proposition~\ref{prop:relaxed}. Replace one plan of an atom by the identity.
This lowers $a\bar r+b\Phi_m$ by at most $(a+2b)r_{\pi_i}/m$ and lowers
$\bar c$ by $c_{\pi_i}/m$. Optimality gives $c_{\pi_i}\le(a+2b)r_{\pi_i}$. As in
\eqref{eq:radius}, all $r_{\pi_i}$ and $c_{\pi_i}$ are then bounded by a fixed
constant, no matter how small the weight of the atom is.

\emph{Step 2: one family.} Apply Lemma~\ref{lem:mix} at most twice. This gives
one $m$-tuple with averages at least $(r+\frac78\eps,z+\frac78\eps)$ and
average cost at most $B_{n,d,m}(r+\eps,z+\eps)+\frac18\eps$.
Lemma~\ref{lem:mix} needs a bound on the individual costs in its input. After
the first application they are at most $m$ times the average cost, and
$r_\pi\le c_\pi+P_1(1)+1$ by \eqref{eq:scalarprice}.

\emph{Step 3: every pair in turn.} Apply Lemma~\ref{lem:balance} to all pairs
of plans, in a fixed order, and repeat this sweep. Up to small errors a step
replaces the vector $(r_{\pi_i})_i$ and the vector $(\delta(\pi_i,\pi_j))_{i<j}$
by their averages under one transposition of the labels, and the cost vector by
at most its average. Each such averaging is an orthogonal projection. The only
vectors fixed by all of them are constant, since any plan and any pair can be
moved to any other by transpositions. On the vectors with sum zero a sweep
therefore has norm less than one. After a fixed number of sweeps all vectors
are within $\eps/8$ of constants, if the errors in the single steps were chosen
small enough. For the costs we use that the averaging matrices have nonnegative
entries. We obtain
\[
 r_{\pi_i}\ge r+\tfrac12\eps,\qquad\delta(\pi_i,\pi_j)\ge z+\tfrac12\eps,\qquad
 c_{\pi_i}\le B_{n,d,m}(r+\eps,z+\eps)+\eps .
\]
Hamming distance is at least $Q\delta$, so all constraints hold strictly. Let
$n\to\infty$ and then $\eps\downarrow0$, using the continuity of $C_m$. Taking
$z=\eps$ shows the claim at $z=0$ for distinct plans.

\emph{All scales.} Only finitely many tolerances and lemmas were used. On a
grid of fixed ratio $1+\eta$ their exceptions have vanishing total probability.
The unscaled minimum $cd^3$ in the theorem is nondecreasing in $d$ at fixed
$r,z$. Between grid points the normalized minimum therefore changes by a factor
between $(1+\eta)^{-3}$ and $(1+\eta)^3$. Let $\eta\downarrow0$. \qed

\section{Two plans: the contested rows}\label{sec:pair}

By Theorem~\ref{thm:individual} the threshold of a pair is
$\Gamma_2(z)=C_2(1,z)-\kappa$, and by \eqref{eq:Cm} it is determined by the
price function $P_2(a,b)$. We now compute the effect of a small price $b$ for
disagreement. Recall $H$, $\lambda$, $I$ and $K$ from
\eqref{eq:H}--\eqref{eq:IK}.

\begin{proposition}[Price response of a pair]\label{prop:pair}
As $b\downarrow0$,
\begin{equation}\label{eq:gain}
 P_2(1,b)-P_2(1,0)\sim C_{\rm gain}\,b^{3/2},\qquad
 C_{\rm gain}=\frac43\,I\sqrt{\frac{I}{\lambda K}} .
\end{equation}
\end{proposition}

The power $3/2$ can be anticipated. With $b=0$ both plans follow the same
optimum. A small $b>0$ makes them disagree on a few contested rows. The
derivative of $P_2(1,b)$ is the normalized number of these rows, by the
envelope theorem. We shall describe them by a band between two thresholds and
find the width $\mu$ of the band. One would expect $\mu$ to be proportional to
$b$. But a band of small width is a small shift of the single-plan solution
$H$, and to first order such a shift costs nothing, because its shape $-H'$
solves the linearized equation. The first effect that opposes the reward is
quadratic. The balance reads $\mu^2\asymp b$, so the number of contested rows
is of order $\sqrt b$, and its integral is of order $b^{3/2}$.

The calculation uses only the tree formula \eqref{eq:treeprice} and results on
a single plan. It does not use Theorem~\ref{thm:main}. We fix $a=1$, write
$\beta=2b\in(0,\frac12)$, and let $t$ be the tree scale. In this section
$\Psi(x)=1/(1+e^{-x})$ is the logistic distribution function and $\mu_0$ its
law. We abbreviate $f_-(x)=f(-x)$.

\subsection{An optimal pair on the tree}\label{sec:pairflow}
Let every vertex carry two units of load, one for each plan. By
\eqref{eq:treeprice} with $m=2$ we minimize the mean length minus $t^2$ times
the reward. If $k$ units use the $M^0$-edge at the root, the reward is
$1-\frac k2+b\one_{\{k=1\}}$. Up to a constant, this amounts to minimizing the
average cost of the two units, where the units on an $M^0$-edge of length $w$ have
the successive costs
\begin{equation}\label{eq:slots}
 \gamma_1=w+t^2(1-\beta),\qquad\gamma_2=w+t^2(1+\beta),
\end{equation}
and $\gamma_1=\gamma_2=w$ on all other edges. The first unit is
cheaper than the second. That is the incentive to disagree.

\paragraph{Messages.} For one plan, let $x$ be the cost at which a vertex can
be matched when one of its neighbors is excluded. It satisfies
$x=\min_i(w_i-x_i)$ over the remaining neighbors, and its law is logistic
\cite[Section~9]{I}. The minimizing neighbor is called the \emph{winner}. For
two plans we record the two cheapest offers. There are two cases. If the
excluded neighbor is the $M^0$-partner, call the ordered pair of offers
$V=(V^-,V^+)$, $V^-\le V^+$. Otherwise call it $F=(F^-,F^+)$. A neighbor with
excluded pair $(l,r)$, $l\le r$, across an edge with costs
$\gamma_1\le\gamma_2$ makes the two offers
\[
 \gamma_1-r\ \le\ \gamma_2-l .
\]
Its first unit replaces the neighbor's dearer alternative $r$, its second unit
the cheaper alternative $l$. So
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item $V$ consists of the two smallest among all $w_i-F_i^+$ and $w_i-F_i^-$;
\item $F$ consists of the two smallest after the offers of the winner $j$ are
replaced by $w_j+t^2(1-\beta)-V_j^+$ and $w_j+t^2(1+\beta)-V_j^-$.
\end{itemize}
By Lemma~\ref{lem:tails} in Appendix~\ref{app:tails} there is a joint law of
$(x,F,V)$ that these rules preserve, with $x$ logistic, $V\le F$ in both
coordinates, and exponential tails that are uniform for $t\le1$ and
$\beta\le\frac12$. We do not claim that it is unique. Every statement below
holds for every such law. As for a single plan in \PI, Section~9, a preserved
law defines messages along all edges of the tree, in both directions.
When summing over edges incident to the root, the intensity measure for
a distinguished edge is $dw$ times the product of two copies of the
law of $(x,F,V)$, one from each side with the edge deleted. This follows
by inserting a point of length $w$ in the Poisson process. It holds
before testing whether the edge belongs to either matching or flow.

\paragraph{The flow and its certificate.} Let every vertex take its two
cheapest offers. Across an edge whose endpoints have excluded pairs
$(l_1,r_1)$ and $(l_2,r_2)$,
\begin{equation}\label{eq:edgetest}
 \text{at least one unit is taken iff }\gamma_1<r_1+r_2,\qquad
 \text{two units iff }\gamma_2<l_1+l_2 .
\end{equation}
Both tests are symmetric, so the endpoints agree. Equality in a test has
probability zero by integration in $w$. Ties between distinct neighbors
have probability zero; equal slots of one neighbor are interchangeable.

This flow is optimal. Let $A_i$ and $B_i$ be the second and third smallest
offers at endpoint $i$ when no neighbor is excluded, and give the vertex the
potential $\alpha_i=(A_i+B_i)/2$. If the edge carries no unit, then
$A_1=r_1$ and $B_2\le\gamma_1-r_1$. If it carries two units, then
$A_1=\gamma_2-l_2$ and $B_2=l_2$. If it carries one unit,
\[
 A_1+B_2=\max(l_1,\gamma_1-r_2)+\min(r_2,\gamma_2-l_1)
  =\min\{\gamma_2,\max(\gamma_1,l_1+r_2)\}.
\]
The same holds with the endpoints exchanged. So $\alpha_1+\alpha_2$ is at most
$\gamma_1$, equal to $\gamma_2$, or between $\gamma_1$ and $\gamma_2$ in the
three cases. Used units cost at most $\alpha_1+\alpha_2$ and unused units at
least this much. The potentials are integrable, and by invariance the expected
sum of $\alpha_1+\alpha_2$ over all units is the same for every flow. Hence no
invariant fractional flow costs less. A competitor may carry extra marks. It is
first coupled to our messages conditionally on the lengths, as in \PI, proof of
Theorem~18.1. So the flow attains $P^t_2(1,b)$. The reward for disagreement at
a vertex is $b$ if its $M^0$-edge carries exactly one unit, and therefore
\begin{equation}\label{eq:subgrad}
 d_t(b)=\frac1t\Pr\{\text{the $M^0$-edge at the root carries exactly one
 unit}\}
\end{equation}
is a subgradient of the convex function $b\mapsto P^t_2(1,b)$.

\subsection{The scale of the band}\label{sec:scale}
Write $U^\pm=F^\pm-x$ and $D^\pm=V^\pm-x$ for the deviations from the
single-plan message. By \eqref{eq:edgetest}, contested edges come from the
differences $U^+-U^-$ and $D^+-D^-$. Put
\[
 \varrho=\max\{t,\E(U^+)_+\},\qquad \nu(dx)=2\Psi(x)\,\mu_0(dx).
\]
We call $x$ the \emph{type} of the vertex. Under $\Pr$ it has law $\mu_0$.
We write $\Pr_\nu$ if the type has law $\nu$ and the conditional law of
everything else given the type is unchanged. For independent logistic
types $x_1,x_2$, the law of $x_1$ conditional on $x_1+x_2>0$ is $\nu$.
This is the reversible law of the chain below, not the one-step law
from an ordinary root. Lemma~\ref{lem:ui} in
Appendix~\ref{app:tails} shows that $\varrho\to0$ as $t\to0$, that $U^\pm/\varrho$
and $D^\pm/\varrho$ are uniformly integrable, and that
\begin{equation}\label{eq:cubic}
 \Pr_\nu\{U^+>2u\}\le\frac{Ct^2\varrho}{u^3}\qquad(32\varrho\le u\le1).
\end{equation}
Appendix~\ref{app:tails} finds used edges with slack at least $u/8$.
Their expected number per vertex is at least a constant times
$u^2\Pr_\nu\{U^+>2u\}$. The extra factor of $u$ in the waste comes
from the slack. Total expected waste is $O(t^2\varrho)$ because the
flow does no worse than two copies of $M^0$.

\subsection{Two balance equations}\label{sec:balance-eq}
Along a subsequence $t\to0$ the pairs $U/\varrho$ converge in law, and
$t^2/\varrho^2\to\theta\in[0,1]$. Let $G_1$ and $G_2$ be the survival functions
of the limits of $U^+/\varrho$ and $U^-/\varrho$, so $G_1\ge G_2$, and put
\[
 M_i(x)=\int_x^\infty G_i,\qquad \delta=G_1-G_2,\qquad
 E(x)=\int_x^\infty\delta=M_1(x)-M_2(x).
\]

\begin{proposition}\label{prop:balance}
Every such limit satisfies, in the sense of distributions,
\begin{equation}\label{eq:pairode}
\begin{aligned}
 \theta(1+\beta)G_1'&=\lambda\bigl[(1-G_1)M_1-G_1M_{1,-}+G_2E_-\bigr],\\
 \theta(1-\beta)G_2'&=\lambda\bigl[(1-G_2)M_1-G_2M_{1,-}-(1-G_1)E\bigr].
\end{aligned}
\end{equation}
Moreover $\varrho=O(t)$ as $t\to0$, uniformly in $\beta\le\frac12$.
\end{proposition}
For $\beta=0$ and $G_1=G_2$ both lines are the equation \eqref{eq:H} of a single
plan with $\theta$ on the left.

\begin{proof}
\emph{Two generations at once.} Follow the winner from a vertex $v_0$ to $v_1$
and from there to $v_2$. The type of the winner of a vertex of type $x$ has law
$K_0(x,dy)=\one_{\{y>-x\}}\mu_0(dy)/\Psi(x)$, for which $\nu$ is reversible. The
other neighbors have offers that exceed the winning one by gaps $g>0$. Their
gaps and types form a Poisson process with intensity
$dg\,\one_{\{y>-x-g\}}\mu_0(dy)$, and their deviations $U$ are fresh. The rules
for $V$ at $v_1$ and for $F$ at $v_0$ become the following.
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item Take the two \emph{largest} among $U^\pm$ at $v_2$ and $U^\pm-g$ for the
other neighbors of $v_1$. These are $-D^+\le-D^-$ at $v_1$.
\item Add $t^2(1-\beta)$ to the smaller and $t^2(1+\beta)$ to the larger one.
\item Take the two \emph{smallest} among these and $g-U^\pm$ for the other
neighbors of $v_0$. This is the pair $U^-\le U^+$ at $v_0$.
\end{enumerate}
If $v_0$ has type law $\nu$, so has $v_2$, and the pairs at $v_0$ and $v_2$ have
the same law. We compare the changes made by the three steps.

\emph{The limit does not depend on the type.} On the scale $\varrho$, another
neighbor matters only if its gap is of order $\varrho$. Given the pair at $v_2$,
the probability of any change beyond the shift (ii) is at most
$C\varrho(1+|U^+|/\varrho+|U^-|/\varrho)$. So in the limit the pair is simply
passed on from $v_2$ to $v_0$. Its conditional mean given the type, for any
bounded test function, is then invariant under $K_0^2$. In the coordinate
$\Psi(x)$ one step from $u$ is uniform on $[1-u,1]$. The two-step
density at $v$ is $-\log(1-\min(u,v))/u$, at least $1/2$ throughout
$[1/2,1]$. Thus every two-step law dominates the same measure of mass
$1/4$, so bounded invariant functions are constant. One step in place
of two gives the same limit for $-D^\pm/\varrho$, with the order reversed.

\emph{First-order rates.} Fix a level $x$. At a vertex of type $q$ let a
\emph{relevant branch} be another neighbor with an entry beyond the level
$\varrho x$. In step (i) the expected number of branches with at least $j$
entries above the level is, to first order,
\[
 \varrho\,\Psi(q)\,M_j(x),\qquad\text{since}\qquad
 \int_0^\infty\Pr\{U>\varrho x+g\}\,dg=\E(U-\varrho x)_+ .
\]
Uniform integrability justifies the limit. The factor $\Psi(q)$ is the mass of
eligible types, and types are independent of deviations in the limit. In
step (iii) the number of branches with at least $j$ entries below the level is
$\varrho\Psi(q)M_j(-x)$. Two relevant branches at once have probability
$O(\varrho^2)$. The average of $\Psi$ under $\nu$ is $\int2\Psi^2d\mu_0=\frac23
=\lambda$. An entry of the pair crosses the level in the following cases.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
& Before the step & Needed in one branch & Rate$/(\lambda\varrho)$\\
\midrule
upper entry rises above $x$ & both below & one entry above & $(1-G_1)M_1$\\
lower entry rises above $x$ & one above & one entry above & $(G_1-G_2)M_1$\\
 & both below & two entries above & $(1-G_1)M_2$\\
upper entry falls below $x$ & one above & one entry below & $(G_1-G_2)M_{1,-}$\\
 & both above & two entries below & $G_2M_{2,-}$\\
lower entry falls below $x$ & both above & one entry below & $G_2M_{1,-}$\\
\bottomrule
\end{tabular}
\end{center}
The shifts (ii) change the survival functions by
$-\varrho\theta(1\pm\beta)G_{1,2}'$ to first order, tested against a smooth
function of the level. The three effects must add up to zero. Subtracting falls
from rises and using $M_2=M_1-E$ gives \eqref{eq:pairode}. The order of the
steps is immaterial at this accuracy. The shift moves an entry by
$O(\varrho^2)$. A branch entry that close to the level has probability
$O(\varrho^2)$. An old entry that close to it, together with a relevant branch, has
probability $o(\varrho)$ at continuity levels.

\emph{Excluding $\theta=0$.} Suppose $\theta=0$. Then
$\varrho=\E(U^+)_+$ eventually, and $M_1(0)=1$ by uniform integrability. By
\eqref{eq:cubic} at $\theta=0$, $G_1(x)=0$ for large $x$. The second equation
reads $G_2(M_1+M_{1,-})=G_1M_1+(1-G_1)M_2$, which is positive for small $x>0$,
so $M_2(0)>0$. Since $G_2\le G_1$, the first equation gives
$G_1(M_1+M_{2,-})\le M_1$. For $x\ge0$ this implies
$-M_1'=G_1\le M_1/M_2(0)$, so $M_1$ never vanishes. This contradicts $G_1=0$
for large $x$. Therefore $\theta$ is bounded away from zero, for all
$\beta\le\frac12$ and all limits.
\end{proof}

From now on we measure deviations in units of $t$ instead of $\varrho$. The same
argument gives \eqref{eq:pairode} with $\theta=1$ for every limit of $U/t$. We
collect three consequences, which hold uniformly in $\beta\le\frac12$. The
functions $G_i$ are continuously differentiable. By \eqref{eq:cubic} and the
reflection between $U$ and $D$,
\begin{equation}\label{eq:Gtails}
 G_1(x)+1-G_2(-x)\le Cx^{-3}\qquad(x\ge1).
\end{equation}
Finally $G_2>0$ everywhere, because $(1-G_2)M_1\ge(1-G_1)E$ and so
$G_2'\ge-C_{\rm loc}G_2$.

\paragraph{The number of contested rows.} Consider the $M^0$-edge at the root,
with length $w<x_1+x_2$. By \eqref{eq:edgetest} it carries exactly one unit if
the gap $x_1+x_2-w>0$ lies between $t^2(1-\beta)-D_1^+-D_2^+$ and
$t^2(1+\beta)-D_1^--D_2^-$. Integrate over $w$, divide by $t$ and let $t\to0$.
The values $-D_i^-/t$ become independent variables with survival $G_1$, and
$-D_i^+/t$ with survival $G_2$. With $\Pr\{x_1+x_2>0\}=\frac12$ and
$\E(X_1+X_2)_+=\int\Pr\{X_1>x\}\Pr\{X_2>-x\}\,dx$, \eqref{eq:subgrad} converges
along the subsequence to
\begin{equation}\label{eq:contested}
 d(b)=\frac12\int(G_1G_{1,-}-G_2G_{2,-})\,dx
     =\frac12\int\delta\,(G_{1,-}+G_{2,-})\,dx .
\end{equation}

\subsection{The width of the band}\label{sec:width}
Let $\mu=\int\delta=E(-\infty)$ be the mean width. We find its size as
$\beta\to0$.

\begin{lemma}[Quadratic balance]\label{lem:quadratic}
For every solution of \eqref{eq:pairode} with $\theta=1$ obtained above,
\begin{equation}\label{eq:quadratic}
 \lambda\int\delta\,\bigl[G_{2,-}E+G_{1,-}E_-\bigr]dx
 =2\beta\int G_{1,-}(-G_2')\,dx .
\end{equation}
\end{lemma}
The left side is quadratic in the band, since $E$ is an integral of $\delta$.
The right side is the reward.

\begin{proof}
Define
\[
 \cL f=f'+\lambda(M_1+M_{1,-})f
   -\lambda\Bigl[(1-G_1)\int_x^\infty f+G_1\int_{-x}^\infty f\Bigr].
\]
The difference of the two lines of \eqref{eq:pairode} is
\begin{equation}\label{eq:difference}
 \cL\delta=-\beta(G_1'+G_2')-\lambda\delta E_- .
\end{equation}
We test this with $G_{1,-}$. The adjoint of the integral terms, applied to
$G_{1,-}$ at the point $y$, is
\[
 \int_{-\infty}^yG_{1,-}(1-G_1)+\int_{-y}^\infty G_{1,-}G_1
 =\int_{-\infty}^yG_{1,-}=M_1(-y),
\]
where the second integral was reflected. So
$\cL^*G_{1,-}=G_1'(-\,\cdot\,)+\lambda(M_1+M_{1,-})G_{1,-}-\lambda M_{1,-}$, and
the first line of \eqref{eq:pairode} at $-x$ turns this into
\begin{equation}\label{eq:adjoint}
 \cL^*G_{1,-}=\lambda G_{2,-}E-\beta\,G_1'(-\,\cdot\,).
\end{equation}
The linear terms have disappeared. Integrating by parts,
$\int\delta(x)G_1'(-x)\,dx=\int G_{1,-}\delta'\,dx$. Hence
\[
 \lambda\int\delta\,G_{2,-}E-\beta\int G_{1,-}(G_1'-G_2')
 =-\beta\int G_{1,-}(G_1'+G_2')-\lambda\int G_{1,-}\,\delta E_- ,
\]
which is \eqref{eq:quadratic}. The tails \eqref{eq:Gtails} justify all
integrations.
\end{proof}

\begin{lemma}\label{lem:width}
As $\beta\downarrow0$, for every choice of the limits, $G_1,G_2\to H$ locally
uniformly, $\delta/\mu\to-H'$ in $L^1$, and
\begin{equation}\label{eq:width}
 \mu\sim\sqrt{\frac{2\beta I}{\lambda K}}=\sqrt{\frac{4bI}{\lambda K}},
 \qquad d(b)\sim\mu I=2I\sqrt{\frac{I}{\lambda K}}\,\sqrt b .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The band closes.} By \eqref{eq:Gtails} and \eqref{eq:pairode} the $G_i$
have locally uniform limits along subsequences $\beta\to0$. In the limit
\eqref{eq:quadratic} gives $\int\delta G_{2,-}E=0$ with $G_{2,-}>0$. So
$\delta E=0$, and $\int\delta E=\mu^2/2$ shows $\mu=0$. The common limit solves
\eqref{eq:H} and has cubic tails, so it is $H$. The integral on the right of
\eqref{eq:quadratic} therefore tends to $I>0$. The left side is at most
$2\lambda\mu^2$. Hence $\mu\ge c\sqrt\beta$ for small $\beta$.

\emph{The band stays in place.} We show that
\begin{equation}\label{eq:moment}
 \int(1+|x|^{3/2})\,\delta(x)\,dx=O(\mu).
\end{equation}
Write \eqref{eq:difference} as
\[
 \delta'+\lambda(M_1+M_{1,-})\delta
 =\lambda[(1-G_1)E+G_2E_-]+\beta(-G_1'-G_2').
\]
Here $M_1+M_{1,-}\ge|x|-C$ and $E\le\mu$. Multiply by the weight $x^{1/2}$ on
$[1,\infty)$ and by $x$ on $[0,1]$, and integrate over $x>0$. By
\eqref{eq:Gtails} all integrals converge, and
$\int_0^\infty x^{1/2}E=\frac23\int_0^\infty x^{3/2}\delta$. The left side is at
least $\lambda\int_0^\infty x^{3/2}\delta$ up to $O(\int_0^\infty
(1+x^{1/2})\delta)$. The right side is at most
$\frac23\lambda\int_0^\infty x^{3/2}\delta+O(\mu+\beta)$. Since
$x^{1/2}\le\epsilon x^{3/2}+C_\epsilon$, this bounds the positive part of
\eqref{eq:moment} by $O(\mu+\beta)=O(\mu)$. On the negative side use the
reflected weight. Now $(1-G_1)E$ contributes $O(\mu)$ by \eqref{eq:Gtails}, and
the term with $G_2E_-$ is bounded by the positive moment just obtained.

\emph{The shape is unique.} Divide \eqref{eq:difference} by $\mu$. Since
$\beta/\mu\to0$ and $E\le\mu$, the functions $\delta/\mu$ are locally bounded
and equicontinuous. By \eqref{eq:moment} every limit $f$ is a probability
density. It satisfies $\cL_Hf=0$, where $\cL_H$ is the operator with $G_1$
replaced by $H$. Differentiating \eqref{eq:H} shows that $f_0=-H'$ is one
solution. Suppose $f$ is another and let $g=f-f_0$, so $\int g=0$. Then
$\cL_H|g|\le0$ almost everywhere. By \eqref{eq:adjoint} with $\delta=0$ and
$\beta=0$, $\cL_H^*H_-=0$. Hence $\int H_-\,\cL_H|g|=0$ with $H_->0$, and so
$\cL_H|g|=0$. This forces $\operatorname{sgn}g(x)\int_x^\infty g=
\int_x^\infty|g|$ wherever $g(x)\ne0$, since $1-H>0$. So $g$ cannot change sign
to the right of a point where it is nonzero. As $\int g=0$, $g$ vanishes.

\emph{The constants.} Now $\delta/\mu\to-H'$ in $L^1$ and $E/\mu\to H$
uniformly. Divide \eqref{eq:quadratic} by $\mu^2$. The left side tends to
$\lambda\int(-H')H_-(H+H_-)=\lambda K$. The right side is $2\beta I/\mu^2$ up to
a factor tending to one. This gives $\mu$. By \eqref{eq:contested},
$d(b)\sim\frac12\mu\int(-H')\,2H_-=\mu I$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
The convex functions $b\mapsto P^t_2(1,b)$ converge to $P_2(1,b)$. At a point
$b$ where the limit is differentiable, all subgradients $d_t(b)$ converge to
its derivative. So the derivative of $P_2(1,\cdot)$ is $d(b)$ at almost every
$b$, and \eqref{eq:width} describes it. Integrate from $0$ to $b$.
\end{proof}

\subsection{From price to separation}\label{sec:conj}

\begin{lemma}\label{lem:conj}
Let $2\le m<\infty$ and suppose that
$P_m(1,b)-P_m(1,0)\sim\vartheta\,C_{\rm gain}\,b^{3/2}$ as $b\downarrow0$, with
$\vartheta>0$. Then $\Gamma_m(z)\sim c_2z^3/\vartheta^2$ as $z\downarrow0$.
\end{lemma}
\begin{proof}
Changing $t$ in \eqref{eq:treeprice} gives
$P_m(\theta a,\theta b)=\theta^{3/2}P_m(a,b)$. Also $P_m(a,0)=P_1(a)$, the
function in \eqref{eq:scalarprice}. By \eqref{eq:Cm},
\[
 \Gamma_m(z)=\sup_{b\ge0}\{bz-W(b)\},\qquad
 W(b)=\inf_{a\ge0}\bigl\{P_1(a)-a+\kappa+[P_m(a,b)-P_m(a,0)]\bigr\}.
\]
The function $P_1(a)-a+\kappa$ is nonnegative and vanishes only at
$a_*=3\kappa$. The bracket is nonnegative. At $a_*$ it is $O(b^{3/2})$, so all
minimizers tend to $a_*$ as $b\downarrow0$. Near $a_*$ the bracket equals
$a^{3/2}[P_m(1,b/a)-P_m(1,0)]\sim\vartheta C_{\rm gain}b^{3/2}$, uniformly.
Hence $W(b)\sim\vartheta C_{\rm gain}b^{3/2}$.

$W$ is convex with $W(0)=0$, so $W(b)/b\ge W(b_0)/b_0>0$ for $b\ge b_0$. For
small $z$ the supremum therefore involves only small $b$. The maximum of
$bz-Cb^{3/2}$ is attained at $\sqrt b=2z/(3C)$ and equals $4z^3/(27C^2)$. With
$C=\vartheta C_{\rm gain}$ and
$C_{\rm gain}^2=\frac{16}9I^3/(\lambda K)$ this is
$\lambda K z^3/(12I^3\vartheta^2)=c_2z^3/\vartheta^2$.
\end{proof}

For $m=2$ this proves $\Gamma_2(z)\sim c_2z^3$. It also settles positivity.

\begin{lemma}\label{lem:positive}
For $2\le m\le\infty$ the function $\Gamma_m$ is continuous and strictly
increasing from $0$ to $\infty$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:relaxed}, $\Gamma_m$ is continuous, convex and
nondecreasing, $\Gamma_m(0)=0$, and $\Gamma_m(z)\ge\kappa(z/2)^3-\kappa$.
Delete one uniformly chosen plan from an $(m+1)$-tuple. The expected
averages over the remaining plans and pairs are unchanged. Applying
this to a maximizer in \eqref{eq:price} and taking limits gives
$P_{m+1}\le P_m$. Thus \eqref{eq:Cm} gives $\Gamma_m\ge\Gamma_2$
for finite $m$, and \eqref{eq:Ccompare} passes this to $m=\infty$.
Since $\Gamma_2(z)>0$ for small $z>0$, $\Gamma_m$ is positive on
$(0,\infty)$. A convex function that vanishes at zero and is positive elsewhere
is strictly increasing.
\end{proof}

\section{Families of ordered plans}\label{sec:families}

For $m$ plans we record $m$ offers instead of two. There are now $m-1$ gaps
between consecutive offers. The new question is how the total width is divided
among them. We show that all gaps are equal at leading order.

\begin{proposition}\label{prop:family}
For fixed $2\le m<\infty$, as $b\downarrow0$,
\[
 P_m(1,b)-P_m(1,0)\sim\vartheta_mC_{\rm gain}\,b^{3/2},\qquad
 \vartheta_m=\sqrt{\frac{2(m-1)}m}\cdot\frac{m+1}{3(m-1)} .
\]
\end{proposition}

By Lemma~\ref{lem:conj}, $\Gamma_m(z)\sim c_2z^3/\vartheta_m^2$, and
$\vartheta_m^{-2}=9m(m-1)/(2(m+1)^2)$. The constants in the following proof may
depend on $m$. Uniformity in $m$ is obtained at the end from monotonicity.

\subsection{Ordered messages}\label{sec:ordered}
Put
\[
 \eta_i=\frac{m+1-2i}{m-1}\qquad(1\le i\le m),
\]
so $\eta_1=1$, $\eta_m=-1$ and $\eta_i-\eta_{i+1}=2/(m-1)$. If $k$ of the $m$
units use an $M^0$-edge, the reward in \eqref{eq:treeprice} is
$(1-\frac km)+b\phi_m(\frac km)$. In units of $1/m$ its decrements show that the
$i$th unit on an $M^0$-edge costs
\begin{equation}\label{eq:mslots}
 \gamma_i=w+t^2(1-\beta\eta_i),\qquad \gamma_1\le\dots\le\gamma_m .
\end{equation}
On other edges $\gamma_i=w$. Store the $m$ cheapest offers of a vertex in
decreasing order $r_1\ge\dots\ge r_m$. A neighbor with this list makes the
increasing offers $\gamma_i-r_i$. The lists $V$ and $F$ are defined as before,
and Lemma~\ref{lem:tails} gives a preserved law.

Across an edge with excluded lists $r$ and $s$, at least $i$ units are taken iff
$\gamma_i<r_i+s_i$. Suppose that $k$ units are taken. Add the $m$th full offer
at one end and the $(m+1)$st at the other. For $0<k<m$ this gives
\begin{equation}\label{eq:mclip}
 \max(\gamma_k-s_k,r_{k+1})+\min(\gamma_{k+1}-r_{k+1},s_k)
 =\min\{\gamma_{k+1},\max(\gamma_k,r_{k+1}+s_k)\}.
\end{equation}
For $k=0$ the sum is at most $\gamma_1$, and for $k=m$ it is $\gamma_m$. So the
average of the $m$th and $(m+1)$st offers is an optimal potential, as in
Section~\ref{sec:pairflow}. A subgradient of $b\mapsto P^t_m(1,b)$ is
$t^{-1}\E\phi_m(k/m)$, where $k$ is the load of the $M^0$-edge at the root.

\subsection{Balance equations for all ranks}\label{sec:mode}
Lemma~\ref{lem:ui} holds for the largest entry of $F-x$ and the smallest of
$V-x$. In the limit let $G_i$ be the survival function of the $i$th
\emph{largest} scaled entry of $F-x$, and put
\[
 M_i(x)=\int_x^\infty G_i,\qquad\delta_i=G_i-G_{i+1},\qquad
 E_i=M_i-M_{i+1}\quad(1\le i<m),
\]
$\delta=\sum\delta_i=G_1-G_m$, $E=\sum E_i$ and $\mu=\int\delta$. The two-step
update is as before, now with the $m$ largest and then the $m$ smallest entries.
The $i$th largest entry is shifted by $t^2(1+\beta\eta_i)$, because the $i$th
largest entry comes from slot $m+1-i$ and $\eta_{m+1-i}=-\eta_i$.

A single branch has at least $j$ entries above the level at rate $M_j$, and at
least $j$ below it at rate $M_{j,-}$. These counts are nested, not independent.
The $i$th entry rises above the level if $r<i$ old entries are above it and the
branch has at least $i-r$. It falls below if $r\ge i$ old entries are above and
the branch has at least $r-i+1$ below. The probabilities that exactly $r$ old
entries are above it are $1-G_1,\delta_1,\dots,\delta_{m-1},G_m$ for
$r=0,\dots,m$. Hence
\[
 \text{rise}=(1-G_1)M_i+\sum_{r=1}^{i-1}\delta_rM_{i-r},\qquad
 \text{fall}=\sum_{r=i}^{m-1}\delta_rM_{r-i+1,-}+G_mM_{m-i+1,-}.
\]
Summation by parts gives, for $1\le i\le m$,
\begin{equation}\label{eq:mode}
 \theta(1+\beta\eta_i)G_i'=\lambda\Bigl[(1-G_i)M_1-G_iM_{1,-}
  -\sum_{j<i}(1-G_{i-j})E_j+\sum_{j\le m-i}G_{i+j}E_{j,-}\Bigr].
\end{equation}
For $m=2$ this is \eqref{eq:pairode}.

If $\theta=0$, then $M_1(0)=1$ and $G_1$ has bounded support to the right. Near
$0$ on the right, where $M_1,G_1>0$, all $G_i$ are positive: the first rank with
$G_i=0$ would have a positive rise and no fall. So $M_m(0)>0$. The equation for
$i=1$ gives $G_1(M_1+M_{m,-})\le M_1$, which is impossible as before. We can thus
measure in units of $t$ and set $\theta=1$. The tails \eqref{eq:Gtails}, with
$G_m$ in place of $G_2$, and positivity follow as for a pair.

Exactly $i$ units use the $M^0$-edge when the gap lies between the thresholds of
units $i$ and $i+1$. As in \eqref{eq:contested}, and because
$\phi_m(\frac im)=\phi_m(1-\frac im)$, the subgradients converge along
subsequences to
\begin{equation}\label{eq:mcontested}
 d_m(b)=\frac12\sum_{i<m}\phi_m\Bigl(\frac im\Bigr)
  \int\delta_i\,(G_{i,-}+G_{i+1,-})\,dx .
\end{equation}

\emph{The gaps close.} Averaging over pairs of plans shows
$P_m(1,0)\le P_m(1,b)\le P_2(1,b)$. By convexity and \eqref{eq:gain} the
derivative of $P_m(1,\cdot)$ at $b$ is at most
$[P_2(1,2b)-P_2(1,0)]/b=O(\sqrt b)$. It is given by \eqref{eq:mcontested} at
almost every $b$. We restrict $b$ to such points. In a limit $b\downarrow0$ all
$G_i$ are positive, so all $\delta_i$ vanish and all $G_i$ tend to $H$. In
particular $\mu\to0$.

\subsection{All gaps are equal}\label{sec:gaps}
Subtracting \eqref{eq:mode} for $i+1$ from that for $i$ gives, for $1\le i<m$,
\begin{equation}\label{eq:mdiff}
\begin{gathered}
 \delta_i'+\lambda(M_1+M_{1,-})\delta_i
 =\lambda\bigl[(1-G_1)E_i+G_1E_{m-i,-}+\mathcal R_i\bigr]-\beta\,\mathcal T_i,\\
 \mathcal R_i=\sum_{j<i}\delta_{i-j}E_j-\delta E_{m-i,-}
   +\sum_{j<m-i}\delta_{i+j}E_{j,-},\qquad
 \mathcal T_i=\eta_iG_i'-\eta_{i+1}G_{i+1}' .
\end{gathered}
\end{equation}
Here $|\mathcal R_i|\le3\mu\delta$. The gaps $i$ and $m-i$ are coupled through
the reflected term.

\emph{Total width.} Sum over $i$. The linear part becomes $\cL\delta$ with the
operator of Section~\ref{sec:width}, and
$\sum_i\mathcal T_i=G_1'+G_m'$. Equation \eqref{eq:mode} for $i=1$ gives
$\cL^*G_{1,-}=\lambda\sum_{j<m}G_{1+j,-}E_j-\beta G_1'(-\,\cdot\,)$. Testing with
$G_{1,-}$ as in Lemma~\ref{lem:quadratic} shows that
$2\beta\int G_{1,-}(-G_m')$ is $O(\mu^2)$. So $\mu\ge c\sqrt\beta$. The proof of
\eqref{eq:moment} applies to the sum, with an extra term $O(\mu\delta)$. Hence
the functions $\delta_i/\mu$ are tight, locally bounded and equicontinuous. Pass
to limits $f_i$, with $\sum_i\int f_i=1$, and $\beta/\mu^2\to\chi<\infty$.

\emph{Shapes.} The sum $f_i+f_{m-i}$ solves $\cL_Hf=0$ and is a multiple of
$f_0=-H'$ by Lemma~\ref{lem:width}. The difference $g=f_i-f_{m-i}$ solves the
same equation with the opposite sign in front of $H\int_{-x}^\infty g$. Again
$\cL_H|g|\le0$, and testing with $H_-$ forces equality. Where $g(x)\ne0$ this
gives two conditions. The direct integral shows that $g$ keeps its sign to the
right of $x$, so $g$ has one sign overall. The reflected integral shows
$\int_{-x}^\infty|g|=0$. So $g(x)\ne0$ is possible only for $x\le0$. For $x>0$
the equation then reduces to $H(x)\int_{-x}^\infty g=0$, and $x\to\infty$ gives
$g=0$. Therefore
\[
 f_i=w_if_0,\qquad w_i=w_{m-i}\ge0,\qquad\sum_{i<m}w_i=1 .
\]

\emph{Proportions.} Average \eqref{eq:mdiff} over $i$ and $m-i$, test with
$G_{1,-}$ and divide by $\mu^2$. Put $A=\int f_0H_-H$ and
$A'=\int f_0H_-^2$, so $A+A'=K$, and $\sigma_i=\sum_{j<i}w_{i-j}w_j$. The adjoint
term tends to $\lambda Aw_i$. The three terms of $\mathcal R_i$ tend to
$A\sigma_i$, $-A'w_i$ and $A'\sigma_{m-i}$. The last term tends to
$\chi(\eta_i-\eta_{i+1})I=2\chi I/(m-1)$. Together
\begin{equation}\label{eq:proportions}
 \lambda K\Bigl[w_i-\tfrac12(\sigma_i+\sigma_{m-i})\Bigr]
 =\frac{2\chi I}{m-1}\qquad(1\le i<m).
\end{equation}
Regard $w$ as a function on the integers modulo $m$ with $w_0=0$. By symmetry
$\sigma_i+\sigma_{m-i}$ is the cyclic convolution $(w*w)_i$. So $2w_i-(w*w)_i$
takes the same value for all $i\ne0$.

This forces the $w_i$ to be equal. Let $w_i$ be the largest and $w_j$ the
smallest value among the nonzero indices. In $(w*w)_i=\sum_kw_kw_{i-k}$ the terms
$k=0$ and $k=i$ vanish. The remaining $w_k$ have sum $1-w_i$, so
$(w*w)_i\le w_i(1-w_i)$. In the same way $(w*w)_j\ge w_j(1-w_j)$. Hence
\[
 0=\bigl[2w_i-(w*w)_i\bigr]-\bigl[2w_j-(w*w)_j\bigr]
 \ge(w_i-w_j)(1+w_i+w_j),
\]
and $w_i=w_j$. All $w_i$ equal $1/(m-1)$.

\begin{proof}[Proof of Proposition~\ref{prop:family}]
With $w_i=1/(m-1)$ we have $(w*w)_i=(m-2)/(m-1)^2$ for $i\ne0$. Then
\eqref{eq:proportions} reads $\lambda Km/(2(m-1)^2)=2\chi I/(m-1)$, that is,
\[
 \mu^2\sim\frac{4\beta I(m-1)}{m\lambda K}.
\]
Compared with \eqref{eq:width}, the total width has the additional factor
$\sqrt{2(m-1)/m}$. The heights satisfy
$\sum_{i<m}\phi_m(\frac im)=\frac{m+1}3$. So \eqref{eq:mcontested} gives
\[
 d_m(b)\sim\mu I\cdot\frac{m+1}{3(m-1)} .
\]
This holds for every subsequence. The ratio to the pair response $d(b)$ is
$\vartheta_m$. Integrate over $b$ as in the proof of
Proposition~\ref{prop:pair}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:small}}\label{sec:smallproof}
Lemma~\ref{lem:conj} and Propositions~\ref{prop:pair} and~\ref{prop:family} give
$\Gamma_2(z)\sim c_2z^3$ and the ratio for fixed $m$. For the infinite family use
\eqref{eq:Ccompare} at $r=1$:
\[
 \Gamma_m(z)\le\Gamma_\infty(z)\le\Gamma_m\Bigl(\frac{mz}{m-1}\Bigr).
\]
Divide by $c_2z^3$. Let $z\downarrow0$ at fixed $m$, and then $m\to\infty$. Both
sides tend to $9/2$.

The limiting ratios $\vartheta_m^{-2}$ increase strictly in $m$, since
\[
 \frac{\vartheta_{m+1}^{-2}}{\vartheta_m^{-2}}
 =\frac{(m+1)^3}{(m-1)(m+2)^2}>1,\qquad
 (m+1)^3-(m-1)(m+2)^2=3m+5 .
\]
This gives $\Gamma_{m+1}(z)>\Gamma_m(z)$ for small $z$ depending on $m$. For the
uniformity fix a large $m_0$. For $m\ge m_0$ both $\Gamma_m(z)/(c_2z^3)$ and its
limit lie between the corresponding values for $m_0$ and $\infty$, which are
close to each other. Finitely many $m<m_0$ remain. \qed

This uniformity concerns the deterministic functions $\Gamma_m$. It does not
make the approximation by finite matrices uniform in $m$.

\section{Counting the plans}\label{sec:count}

We now prove Theorem~\ref{thm:main}. Theorem~\ref{thm:individual} describes
each fixed number of plans. Two questions remain. What happens at and just
below the limiting threshold? And why does the number become exponential as soon
as the threshold is passed? Throughout, $z>0$ is fixed, and all plans
have $c_\pi\le A$ for a fixed $A$. The proofs treat one scale $d$ at a time.
Section~\ref{sec:mainproof} combines the scales in a window.

\subsection{A bounded number of rows and blocks}\label{sec:lowdim}
The set of moved rows of a cheap plan looks like a subset of $n$ rows. It has
far less freedom than that. All cheap plans live, up to small errors, on the
same $O(Q)$ rows, and there they are nearly constant on $O(L)$ blocks. We
identify $S_\pi$ with its indicator vector in $\{0,1\}^n$.

\begin{lemma}\label{lem:lowdim}
For every $e>0$ there are constants $A_e,C_e$ and, outside a small exception
and the event that \eqref{eq:jumpcap} fails, a set $\mathcal X$ of at most $A_eQ$
rows with a partition into at most $C_eL$ blocks of at most $C_eh$ rows, such
that every plan with $c_\pi\le A$ satisfies
\begin{equation}\label{eq:lowdim}
 |S_\pi\setminus\mathcal X|\le eQ,\qquad
 \|S_\pi-\mathsf PS_\pi\|^2\le2eQ .
\end{equation}
Here $\mathsf P$ replaces a vector by its average on each block and by zero off
$\mathcal X$.
\end{lemma}
\begin{proof}
Follow the free map $f$ from uniform starting rows as in
Section~\ref{sec:sample}, restarting at repeats, until $A'Q$ rows are found. This
gives $O(L)$ runs. A cheap plan consists of $O(L)$ paths of $f$ besides its
cyclic rows, by \eqref{eq:jumpcap}. By \PI, Lemma~11.1, for $A'$ large all but
$eQ/2$ of their rows are in the sample. The cyclic rows form a final part of
each run. Remove them, at most $eQ/2$ in number, and call the rest $\mathcal X$.

If a row in a run is moved but the next row $f(v)$ of the run is not, then $v$
did not take the free arc, since column $f(v)$ is still used by its own row. So
the plan has a jump at $v$. Along all runs together $S_\pi$ therefore drops from
1 to 0 at most $O(L)$ times, and it rises at most $O(L)$ times. Cut each run into
blocks of $\lfloor\tau h\rfloor$ rows and one shorter block. At most $O(L)$
blocks are not constant for $S_\pi$, and they contain $O(\tau hL)=O(\tau Q)$
rows. Choose $\tau$ small.
\end{proof}

\subsection{How the finite thresholds approach the limit}\label{sec:approach}

\begin{proposition}\label{prop:rate}
$\Gamma_m(z)\uparrow\Gamma_\infty(z)$, and
$m[\Gamma_\infty(z)-\Gamma_m(z)]\to\ell_z=z\Gamma_{\infty,-}'(z)$, where
$\Gamma_\infty(z)\le\ell_z<\infty$. In particular
$\Gamma_m(z)<\Gamma_\infty(z)$ for every finite $m$.
\end{proposition}
\begin{proof}
A family of $m+1$ plans contains one of $m$ plans, so $\Gamma_m$ is
nondecreasing in $m$. By \eqref{eq:Ccompare},
\begin{equation}\label{eq:lowerrate}
 \Gamma_\infty\bigl((1-\tfrac1m)z\bigr)\le\Gamma_m(z)\le\Gamma_\infty(z).
\end{equation}
The convex function $\Gamma_\infty$ has a finite left derivative at $z$, and it
is at least $\Gamma_\infty(z)/z>0$, because $\Gamma_\infty(0)=0$.
From \eqref{eq:lowerrate}, $\limsup m[\Gamma_\infty(z)-\Gamma_m(z)]\le\ell_z$.

For the other direction we show that the lower bound in \eqref{eq:lowerrate} is
nearly attained. Fix $\eps\in(0,z/2)$. We claim that for all large $m$
\begin{equation}\label{eq:upperrate}
 \Gamma_m(z)\le\Gamma_\infty\bigl((1-\tfrac1m)z+\tfrac\eps m\bigr).
\end{equation}
Take $k$ plans with $r_\pi\ge1$ and mutual distances at least
$((1-\frac1m)z+\frac\eps m)Q$, where $k$ is much larger than $m$. By
Theorem~\ref{thm:individual} their costs $c_\pi$ can be chosen at most
$\kappa+\Gamma_\infty((1-\frac1m)z+\frac\eps m)+o(1)$. This is bounded
independently of $m$ and $k$. Let $p$ be the average of the $k$ vectors $S_\pi$.
Its value $\Phi_\infty(p)$ is $1-\frac1k$ times the average of
$|S_{\pi_i}\triangle S_{\pi_j}|/Q$ over $i<j$. By \eqref{eq:support} and
\eqref{eq:jumpcap} this average differs from the mean distance divided by
$Q$ by $O(L/Q)$. For $k$ large and then $n$ large, $\Phi_\infty(p)$ is at least
$(1-\frac1m)z+\frac{3\eps}{4m}$.

We need $\Phi_m(p)\ge z$. For $\frac jm\le p\le\frac{j+1}m$,
\[
 \frac m{m-1}\phi_\infty(p)-\phi_m(p)
 =\frac{2m}{m-1}\Bigl(p-\frac jm\Bigr)\Bigl(\frac{j+1}m-p\Bigr)
 \le\frac1{2m(m-1)} ,
\]
and by \eqref{eq:sandwich} the left side is also at most
$\phi_\infty(p)/(m-1)\le2p/(m-1)$. Use the first bound on the $A_eQ$ rows of
$\mathcal X$ from Lemma~\ref{lem:lowdim} and the second one elsewhere. The first
bound is smaller by a factor $1/m$, and this is what makes the argument work:
\[
 \frac m{m-1}\Phi_\infty(p)-\Phi_m(p)
 \le\frac1{m-1}\Bigl(\frac{A_e}{2m}+2e\Bigr).
\]
Hence $\Phi_m(p)\ge z+\frac1{m-1}(\frac{3\eps}4-\frac{A_e}{2m}-2e)\ge z$ if first
$e=\eps/8$ and then $m\ge A_e/\eps$. So the average of the $k$ plans is a doubly
stochastic matrix that satisfies the constraints of $B_{n,d,m}(1,z)$. Let
$n\to\infty$ in Proposition~\ref{prop:relaxed}. This proves
\eqref{eq:upperrate}. It follows that
$\liminf m[\Gamma_\infty(z)-\Gamma_m(z)]\ge(z-\eps)\Gamma_{\infty,-}'(z)$. Let
$\eps\downarrow0$.

If $\Gamma_m(z)=\Gamma_\infty(z)$ for some finite $m$, monotonicity would give
equality for all larger $m$. The limit would be $0$, but $\ell_z>0$.
\end{proof}

\subsection{At the limiting threshold the number is subexponential}\label{sec:equality}
A family of many plans with mutual distance above $zQ$ has average distance
$\Phi_\infty$ about $z$. This alone costs $C_\infty(1,z)$, which is the budget at
$u=\Gamma_\infty(z)$. So there is no contradiction yet. The idea is that an
exponentially large family must be \emph{more} diverse than required, by a fixed
amount. Exponentially many plans cannot all have the same rough shape. If we
group them by shape, plans in the same group are already $zQ$ apart, and the
differences between groups come on top.

\begin{proposition}\label{prop:equality}
Fix $c>0$. With high probability no family of $e^{cL}$ plans has $r_\pi\ge1$,
$R_\pi\le F_n(d)+\Gamma_\infty(z)d^3$ for all members, and mutual distances
greater than $zQ$.
\end{proposition}
\begin{proof}
Suppose there is such a family, of size $\mathcal M\ge e^{cL}$. Let $X$ be the
vector $S_\pi$ of a uniformly random member $\pi$. By \eqref{eq:support} two
different members have $\|X-X'\|^2\ge zQ-O(L)$.

\emph{Rough shapes.} The variance $\E\|X-\E X\|^2$ is half the mean of
$\|X-X'\|^2$ for two independent members, so it is at least $(\frac z2-o(1))Q$.
Apply Lemma~\ref{lem:lowdim} with $2e<z/16$. The projection $\mathsf P$ is
orthogonal, so passing from $X$ to $\mathsf PX$ removes at most $2eQ$ of the variance.
At least $zQ/4$ is left for large $L$. The vector $\mathsf PX$ is described by at most $C_eL$
block averages. For a small $\alpha>0$ select the $\lfloor\alpha L\rfloor$ blocks
on which this variance is largest (or all blocks, if there are fewer). They carry
at least a fraction $\min(1,\alpha/C_e)-o(1)$ of it. Round the averages of $X$ on
the selected blocks down to multiples of $q$, and let the label $\mathcal Y$ be the
list of rounded values. There are at most $(2+1/q)^{\alpha L}$ labels. Given the
label, each selected average is known up to $q$, so the conditional variance on
the selected blocks is at most $\alpha L\cdot C_eh\cdot q^2=\alpha C_eq^2Q$. First
choose $q$ small, depending on $z,C_e$ only. Then the label explains a fixed
amount of variance:
\begin{equation}\label{eq:explained}
 \E\bigl\|\E[X\mid\mathcal Y]-\E X\bigr\|^2\ge c'Q,\qquad c'=c'(\alpha)>0 .
\end{equation}
Here we used that projection onto the selected blocks does not increase the left
side. Then choose $\alpha$ so small that there are at most $e^{cL/2}$ labels.

\emph{Diversity within a label.} Draw a member, and then a second member
independently among those with the same label. The probability of drawing the same
member twice is the number of labels divided by $\mathcal M$, at most $e^{-cL/2}$.
Otherwise the two are at distance at least $zQ-O(L)$. So
\[
 2\,\E\bigl\|X-\E[X\mid\mathcal Y]\bigr\|^2\ge(z-o(1))Q .
\]
Add twice \eqref{eq:explained}. The average matrix of the family has
$\Phi_\infty=2\E\|X-\E X\|^2/Q\ge z+2c'-o(1)$, $\bar r\ge1$, and cost at most
$F_n(d)/d^3+\Gamma_\infty(z)=C_\infty(1,z)+o(1)$. By
Proposition~\ref{prop:relaxed} its cost is at least $C_\infty(1,z+c')-o(1)$. This
contradicts the strict increase of $\Gamma_\infty$ in Lemma~\ref{lem:positive}.
\end{proof}

\subsection{Above the limiting threshold the number is exponential}\label{sec:above}
\begin{proposition}\label{prop:above}
Fix $u>\Gamma_\infty(z)$. There is $c>0$ such that, with high probability, the
shell $\mathcal H_n(d,u)$ contains at least $e^{cL}$ plans with mutual distances
greater than $zQ$.
\end{proposition}
\begin{proof}
We draw plans independently from a suitable law on plans and show that two draws
are too close only with exponentially small probability.

\emph{A bounded family.} By continuity of $C_\infty$ there is $\eps>0$ with
$C_\infty(1+\eps,z+2\eps)+2\eps<\kappa+u$. Let $k$ be a large constant. By
Theorem~\ref{thm:individual} and \eqref{eq:Ccompare} there are plans
$\pi_1,\dots,\pi_k$ with
\[
 r_{\pi_i}\ge1+\eps,\qquad\delta(\pi_i,\pi_j)\ge z+2\eps-o(1),\qquad
 c_{\pi_i}\le\kappa+u-\eps .
\]
Let $p$ be the average of the vectors $S_{\pi_i}$. For $k$ large
$\Phi_\infty(p)\ge z+\eps$.

\emph{A random recombination.} Fix $\xi>0$. We construct a random plan $X$, again
identified with its set of moved rows, such that always $c_X\le\kappa+u-\eps/2$
and, for every fixed vector $a\in[-1,1]^n$,
\begin{equation}\label{eq:test}
 \Pr\{|\langle a,X-p\rangle|>\xi Q\}\le C_\xi e^{-c_\xi L}.
\end{equation}
The matrix is fixed here, and the probability refers to the recombination only.
Arrange $\pi_1,\dots,\pi_k$ as the leaves of a binary tree. At an inner node two
plans $X_1,X_2$ have been produced by its children, with $k_1$ and $k_2$ leaves
below them. Cut their circuits as in Section~\ref{sec:cutting}. In each block keep
the arcs of $X_1$ with probability $k_1/(k_1+k_2)$, independently, and otherwise
those of $X_2$. The mean cost of the result is at most the larger of the two
costs. Condition on the cost not exceeding this mean by more than $\eps'$. By
Markov's inequality the condition has probability at least a constant. Then repair
the result by Lemma~\ref{lem:repair}, always choosing the first admissible
permutation in a fixed order.

Consider a test vector $a$. Before conditioning, $\langle a,\cdot\rangle$ is a sum
over independent blocks, each of size $O(\omega h)$. By Hoeffding's inequality it is
within $\eps'Q$ of its mean except with probability $Ce^{-cL}$. Conditioning
increases this probability by at most a constant factor. Deleting excess arcs and
repairing changes at most $\eps'Q$ rows and adds at most $\eps'$ to the cost.
Now add the errors along the tree, which has a fixed number of nodes, and take
$\eps'$ small. This proves \eqref{eq:test} and the cost bound. We did not claim
that the rows of $X$ are independent.

\emph{Two draws.} Let $X,X'$ be independent draws. Then
\[
 \|X-X'\|^2=\langle\mathbf1,X\rangle+\langle\mathbf1,X'\rangle
            -2\langle X,X'\rangle ,\qquad
 \Phi_\infty(p)\,Q=2\langle\mathbf1,p\rangle-2\langle p,p\rangle .
\]
Apply \eqref{eq:test} to $X$ and $X'$ with $a=\mathbf1$, to $X$ with $a=X'$ given
$X'$, and to $X'$ with $a=p$. Except with probability $O(e^{-c_\xi L})$, the
squared distance is at least $(\Phi_\infty(p)-6\xi)Q>zQ$ if $6\xi<\eps$. In the same
way $r_X\ge1$ except with probability $O(e^{-c_\xi L})$. Draw $e^{cL}$ plans
independently, with $2c<c_\xi$. By the union bound all of them satisfy the quota and
all pairs are more than $zQ$ apart, with positive probability. So such a family
exists. Its members have $c_\pi\le\kappa+u-\eps/2\le F_n(d)/d^3+u$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:mainproof}
\emph{Uniformity.} The propositions of this section hold on a grid of values of
$d$ with a fixed ratio, since the exceptional probabilities can be summed. Let
$d\le d'$ be neighbors on the grid and $d''$ between them. A family for quota and
separation at $d'$ also satisfies them at $d''$, and a family for $d''$ satisfies
those at $d$. The normalized costs change by at most the cube of the ratio, and
$F_n(d)/d^3$ is uniformly close to $\kappa$. Each argument above has a fixed margin
in cost. For Proposition~\ref{prop:equality} the margin is
$C_\infty(1,z+c')-C_\infty(1,z)$, which depends on the chosen rate $c$ but not on
$n$. So a ratio close enough to one suffices.

(a) This is Theorem~\ref{thm:individual} with $r=1$. Continuity and monotonicity of
the $\Gamma_m$ are in Lemma~\ref{lem:positive}.

(b) See Proposition~\ref{prop:rate}, Lemma~\ref{lem:positive} and
\eqref{eq:Ccompare}.

(c) $N_n(d,u,z)\ge m$ means that there are $m$ plans in the shell with distances
strictly greater than $znd$. So the comparison with $\Gamma_m(z)$ follows from
(a). If $u<\Gamma_\infty(z)$, then $u<\Gamma_m(z)$ for some fixed $m$, and
$N_n<m$. If $u=\Gamma_\infty(z)$, then $u>\Gamma_m(z)$ for every fixed $m$ by (b),
so $N_n\to\infty$ in probability, uniformly on windows.
Proposition~\ref{prop:equality} for arbitrary $c>0$ gives
$\log N_n=o(L)$. For $u>\Gamma_\infty(z)$ the lower bound is
Proposition~\ref{prop:above}. The upper bound follows from \eqref{eq:jumpcap}.

(d) $D_n(d,u)\ge z$ holds exactly when $\Gamma_{n,2}(d,z)\le u$. For $u>0$ apply (a)
at $z=\Gamma_2^{-1}(u)\pm\eps$. For $u=0$ apply it at $z=\eps$.

(e) The first statement is Proposition~\ref{prop:rate}. For the second fix a small
$\zeta>0$ and let $m_\pm$ be the integer parts of $(1\pm\zeta)\ell_z/v$. As
$v\downarrow0$,
\[
 \Gamma_\infty(z)-\Gamma_{m_\pm}(z)=\frac{(1+o(1))\,v}{1\pm\zeta} .
\]
So $\Gamma_{m_-}(z)<\Gamma_\infty(z)-v<\Gamma_{m_+}(z)$ for all small $v$. For each
such $v$, (c) gives $m_-\le N_n(d,\Gamma_\infty(z)-v,z)<m_+$ with high probability as
$n\to\infty$. Let $v\downarrow0$ and then $\zeta\downarrow0$. This uses only strict
inequalities, so nothing is assumed at a finite threshold, and it gives no joint
rate in $v$ and $n$. \qed

\section{Small separations at finite size, and open questions}\label{sec:finite}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
We construct, from any matrix $Y$, another matrix for which every pair needs a large
allowance. Let $\delta=2Cs^2/n^3$.
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item Add $\delta$ to every entry that is not on the optimal assignment $\sigma$ of
$Y$. This gives $Y'$, for which $\sigma$ is still optimal.
\item Let $\alpha$ be the quota winner at $d$ for $Y'$. Add $\delta$ to every entry of
$Y'$ that is not on $\alpha$. This gives $Y''$.
\end{enumerate}
The optimum of $Y''$ is still $\sigma$. Compared with $\sigma$, a plan $\pi$ has
gained the extra cost
$\delta[\dist(\pi,\sigma)+\dist(\pi,\alpha)-\dist(\sigma,\alpha)]\ge0$. So the set of
plans that meet the quota has not changed. Every such plan $\pi\ne\alpha$ was at
least as expensive as $\alpha$ for $Y'$, almost surely strictly. For $Y''$ it
exceeds $\alpha$ by more than $\delta\dist(\pi,\alpha)$. So $\alpha$ is the quota
winner of $Y''$. If two plans are at distance at least $s$, one of them is at distance
at least $s/2$ from $\alpha$. Its excess over the quota minimum is more than
$\delta s/2=Cs^3/n^3=Cz^3d^3$. Hence $\Gamma_{n,2}(d,z)>Cz^3$ for $Y''$.

The map $Y\mapsto Y''$ is injective up to null sets, since $\sigma$ and $\alpha$ can be
read off from $Y''$. It is piecewise a translation, and it adds $2n(n-1)\delta$ to the
sum of all entries. So the image of the whole space has probability
$e^{-2n(n-1)\delta}\ge e^{-4Cs^2/n}$.
\end{proof}

\paragraph{What is not settled.} Theorem~\ref{thm:main} fixes $z$ while $n\to\infty$.
Proposition~\ref{prop:finite} shows that a separation $s=znd$ of order $\sqrt n$ is
too small for the limiting law. We do not know whether $s/\sqrt n\to\infty$ is enough
for $\Gamma_{n,2}(d,z)\sim c_2z^3$ when $z\to0$ together with $n\to\infty$. Our error
terms are not uniform in $z$. Three further points are open. At a finite threshold we
have no statement about ties. Above $\Gamma_\infty(z)$ we have upper and lower
exponential bounds but no limit for $\log N_n/(nd^2)$. And we know that
$\Gamma_{m+1}(z)>\Gamma_m(z)$ for small $z$, depending on $m$, but not for every $z$.

\appendix

\section{Arithmetic certificate}\label{app:arithmetic}
The accompanying program \texttt{response\_enclosure.py} proves
\begin{gather*}
 0.110837650572739804<c_2<0.110837650572739805,\\
 0.805555655299019580\le I\le0.805555655299019581,\\
 1.042909129611226386\le K\le1.042909129611226387,
\end{gather*}
given the characterization \eqref{eq:H} of $H$. It uses integer arithmetic with
outward rounding. This appendix explains why its brackets are rigorous. It is
independent of the probabilistic limits. A second program,
\texttt{ordered\_slots.py}, checks the edge tests \eqref{eq:edgetest} and the identity
\eqref{eq:mclip} by exhaustive enumeration for small lists with $2\le m\le5$. It
does not test a probability statement.

The letters $h$, $k$, $L$, $N$, $T$, $X$ and $Y$ are local to this appendix and match the program.

\subsection{A bracket for the initial value}\label{app:bracket}
Put $x=\lambda^{-1/2}\mathsf t$, $X=\sqrt\lambda M_H(x)$, $Y=\sqrt\lambda M_H(-x)$,
$h=H(x)$ and $k=H(-x)$. Then \eqref{eq:H} becomes, for $\mathsf t\ge0$,
\[
 X'=-h,\qquad Y'=k,\qquad h'=X-(X+Y)h,\qquad k'=(X+Y)k-Y .
\]
These equations keep $hk-XY$ constant, and it tends to zero at infinity. So $hk=XY$,
and at $\mathsf t=0$ all four functions equal $a=H(0)>0$. A trial solution starts with four
equal values and satisfies $hk=XY$ as well. While all components are
positive, $(X,Y,\rho)$ with $\rho=k/Y$ solves
\[
 X'=-X/\rho,\qquad Y'=\rho Y,\qquad\rho'=\rho(X+Y)-1-\rho^2,\qquad\rho(0)=1 .
\]
The off-diagonal partial derivatives are nonnegative, so $X,Y,\rho$ and hence $k$ are
increasing in $a$. The true solution has $H'(0)\le0$, that is, $a\ge\frac12$, and so
$Y(T)\ge a(1+T)\ge1$ at $T=9$. Since it stays bounded,
\[
 0\le1-k(T)=\int_T^\infty X(v)\exp\Bigl(-\int_T^v(X+Y)\Bigr)dv
 \le\frac{X(T)}{Y(T)}\le X(T).
\]
For two trial values that differ by $10^{-37}$ the program verifies
$k_{\rm low}(T)+X_{\rm low}(T)<1<k_{\rm high}(T)$. By monotonicity the true $a$ lies
between them. In the integration the values of $X,Y,k$ at every mesh point are
intersected with the bounds from the two trial solutions. Monotonicity of $h$ in $a$ is
not used.

\subsection{Taylor steps with remainders}\label{app:taylor}
On a step of length $1/N$ from $\mathsf t_0$ let $r=N(\mathsf t-\mathsf t_0)\in[0,1]$.
The program uses $N=144$, degree $p=62$, the bound $L=11$ for all components at the left
endpoint, $q=(1+2L)/N<\frac14$, and integers in units of $2^{-232}$. Every component $U$
satisfies $|[r^j]U|\le Lq^j$. Indeed, a coefficient of the right side is at most
$(L+2(j+1)L^2)q^j$, and the next coefficient of $U$ is this divided by $N(j+1)$. So the
series converge and solve the initial value problem, and the discarded tail is at most
$2Lq^{p+1}$. The lower Taylor bound for $k$ is positive on the whole step. Then $Y>0$,
$X'=-XY/k$ keeps $X>0$, and $h=XY/k>0$. The invariant also sharpens the computed bounds
for $h$.

Reflect the negative half-line in \eqref{eq:IK}. The integrands on a step become
$\mathsf w=h\,\partial_rk-k\,\partial_rh$ for $I$ and $\mathsf w(h+k)$ for $K$.
No factor for the step size remains. The coefficients satisfy
\[
 |[r^j]\mathsf w|\le2L^2(j+2)^2q^{j+1},\qquad
 |[r^j]\mathsf w(h+k)|\le4L^3(j+3)^3q^{j+1}.
\]
The first bound sums the derivative factors $1,\dots,j+1$, and the second follows by
convolution. Integrate through degree $p-1$ by dividing by $j+1$. The larger majorant has
ratio below $\frac12$ for $j\ge p$, so $8L^3(p+3)^3q^{p+1}$ bounds the error of a step.
Beyond $T$, monotonicity of $H$ and $0\le h,k\le1$ bound the omitted integrals by $2h(T)$
and $4h(T)$. Reciprocals are taken of positive intervals, and square roots are rounded
outward from integer square roots.

\section{Tail estimates for the messages}\label{app:tails}
This appendix proves two facts used in Sections~\ref{sec:pair} and~\ref{sec:families}. Let
$2\le m<\infty$. Lists have $m$ entries. We write $F^+$ and $F^-$ for the largest and
smallest entry of $F$, and similarly for $V$, $U=F-x$ and $D=V-x$. Constants may depend
on $m$, but not on $t\le1$ or $\beta\le\frac12$.

\begin{lemma}\label{lem:tails}
There is a law of $(x,F,V)$ preserved by the message rules, with $x$ logistic, $V\le F$
in every coordinate, and $\Pr\{|F_i|>u\}+\Pr\{|V_i|>u\}\le Ce^{-cu}$ for all $i$ and
$u>0$.
\end{lemma}
\begin{proof}
Clip all entries of $F$ and $V$ at $\pm b_0$. The clipped rules map laws on a compact
convex set continuously into itself. The set consists of laws with logistic $x$ and
$V\le F$. The order is preserved, because $V\le F$ for the winner makes its replaced
offers at least as large. Continuity follows by cutting off distant children, and the
winner is almost surely unique. So there is a fixed point, as in \PI, Lemma~9.1.

We bound its tails uniformly in $b_0$. Let $\mathsf A(u)=\E(u+F^+)_+$. The first offers
$w_i-F_i^+$ of the children form a Poisson process with $\mathsf A(u)$ expected points
below $u$. If none is below $u$, all entries of $F$ and $V$ exceed $u$. If $F^+>u$, at most
$m-1$ children other than the winner, so at most $m$ children in all, make a first offer
below $u$. Hence for $|u|<b_0$
\[
 e^{-\mathsf A(u)}\le\Pr\{F^+>u\}\le\Theta(\mathsf A(u)),\qquad
 \Theta(y)=e^{-y}\sum_{j=0}^m\frac{y^j}{j!}.
\]
The derivative of $\mathsf A$ at $u$ is $\Pr\{F^+>-u\}$. So for $0<u<b_0$
\[
 \frac{d}{du}e^{-\mathsf A(-u)}=\Pr\{F^+>u\}\,e^{-\mathsf A(-u)}
 \le\Theta(\mathsf A(u))\,\Pr\{F^+>-u\}=\Theta(\mathsf A(u))\,\mathsf A'(u).
\]
Integrate over $(0,b_0)$. Since $\mathsf A(-b_0)=0$, we get
$1-e^{-\mathsf A(0)}\le\int_{\mathsf A(0)}^\infty\Theta(y)\,dy$. As the right side tends to
zero when $\mathsf A(0)\to\infty$, this bounds $\mathsf A(0)$. For $u>0$ then
$\mathsf A(u)\ge\mathsf A(0)+u\,\Pr\{F^+>0\}\ge ue^{-\mathsf A(0)}$, so the upper tails are
exponential. For the lower tails, any entry below $-u$ requires a first offer below $-u$,
and $\mathsf A(-u)=\int_u^\infty\Pr\{F^+>v\}\,dv$ is exponentially small. The bounds do not
depend on $b_0$. Let $b_0\to\infty$ and use that distant children have small influence,
uniformly.
\end{proof}

\begin{lemma}\label{lem:ui}
Let $\varrho=\max\{t,\E(U^+)_+\}$. As $t\to0$, uniformly in $\beta\le\frac12$ and in the
choice of the law, $\varrho\to0$, the bound \eqref{eq:cubic} holds, and all entries of
$U/\varrho$ and $D/\varrho$ are uniformly integrable.
\end{lemma}
\begin{proof}
\emph{The total waste is small.} For a single plan let the potential of a vertex be the
average of its two cheapest offers. The \emph{slack} of an edge is its length minus the
two potentials. It is nonnegative off $M^0$ and zero on $M^0$ \cite[proof of Lemma~10.1]{I}.
Let $\mathcal W$ be the expected sum, over the edges at the root, of slack times the load of the
optimal flow, where each unit is a load $1/m$. By invariance $\mathcal W$ is the excess length of the
flow. Let $p_o$ be the load that does not use the $M^0$-edge. Compare the flow with $m$ copies of
$M^0$. Since $\phi_m(p)\le2p$,
\[
 0\le\mathcal W\le t^2\E[p_o+b\phi_m(p_o)]\le t^2(1+\beta)\,\E p_o,\qquad
 \E p_o\le2\,\E(U^+)_+ .
\]
For the last bound, an edge off $M^0$ has $w>x_1+x_2$ and is used only if
$w<F_1^++F_2^+$. So the expected number of such edges at the root is at most
$\E(U_1^++U_2^+)_+$. Altogether $\mathcal W\le3t^2\cdot\varrho$.

\emph{A large $U^+$ causes waste.} Let $32\varrho\le u\le1$. Consider an edge off $M^0$
between endpoints with single-plan messages $x$ and $y$ and with length $w=x+y+g$,
$\frac u2<g<u$. Suppose that
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item $U^+>2u$ at the first endpoint, and $\max(1,1-x)<y<\max(1,1-x)+1$;
\item at the second endpoint the winner has $U^+\le\frac u4$, no other neighbor at gap $v$
has $U^+>\frac u4+v$, and some neighbor at gap less than $\frac u4$ has $U^+\le\frac u4$.
\end{itemize}
Then every entry of $D$ at the second endpoint is at least $-\frac u4$. Since $F\ge V$, also
$U^+\ge-\frac u4$ there. So $g<2u-\frac u4$ is below the sum of the two values of $U^+$, and
the edge carries at least one of the $m$ units. The runner-up at the second endpoint is within
$\frac u4$, so the potentials are at most $x+\frac g2$ and $y+\frac u8$. The slack is at least
$\frac g2-\frac u8\ge\frac u8$.

Now estimate the probability. Given $x$, the interval for $y$ has $\mu_0$-mass at least
$c\Psi(x)$. Given $y\ge1$, the winner has $U^+\le\frac u4$ with probability at least
$1-8\varrho/u\ge\frac34$, by Markov's inequality. The forbidden neighbors have expected
number at most $\E(U^+)_+\le\varrho$. The required ones have expected number at least
$\frac u4(\frac12-\frac{4\varrho}u)\ge cu$, and the two sets are disjoint. So the second
condition has probability at least $cu$. Integrating over $g$,
\[
 \mathcal W\ \ge\ \frac1m\cdot\frac u8\cdot\frac u2\cdot cu\int
 \Pr\{U^+>2u\mid x\}\,\Psi(x)\,\mu_0(dx)\ =\ c'u^3\,\Pr_\nu\{U^+>2u\}.
\]
With the upper bound for $\mathcal W$ this is \eqref{eq:cubic}.

\emph{$\varrho$ tends to zero.} Take a limit law as $t\to0$, using Lemma~\ref{lem:tails}.
It is preserved by the rules with $t=0$. Its flow is optimal for the original lengths, so its
slack is zero. Suppose $\Pr\{U^+>2u\}>0$ for some fixed $u\in(0,1]$.
First, $\Pr\{U^+\le u/4\}>0$: otherwise each nonwinner's first offer would be
more than $u/4$ below its single-plan offer. With positive probability $m$ nonwinning
neighbors have gaps below $u/8$, forcing $F^+<x$ and contradicting $U^+>u/4$.
Restrict the first type $x$ to a bounded interval retaining positive mass of
$U^+>2u$. Take $y$ in a fixed interval so far to the right that $x+y>0$ and
$\Pr\{U^+\le u/4,\ \text{type}>-y\}>0$ throughout. The winner and the required
nearby neighbor in the test above now each have positive probability of meeting
the restrictions, and the forbidden set has finite intensity. The test gives
positive slack, a contradiction. Thus $U^+\le0$
almost surely. Then all entries of $D$ are at least zero. As $D\le U\le U^+\le0$, all
deviations vanish. By the exponential tails $\E(U^+)_+\to0$.

\emph{Uniform integrability.} Under $\mu_0$ the variable $\Psi(x)$ is uniform. So any event has
$\mu_0$-probability at most $v+\Pr_\nu(\cdot)/(2v)$ for every $v\in(0,1)$. Let
$\mathsf Z=(U^+)_+/\varrho$. Optimizing over $v$ in \eqref{eq:cubic} and using $t\le\varrho$
gives
\[
 \Pr\{\mathsf Z>\zeta\}\le C\zeta^{-3/2}\qquad(64\le\zeta\le2/\varrho).
\]
Beyond $2/\varrho$ the probability is $O(\varrho^{3/2})$. Since $U^+$ has bounded moments of
all orders, H\"older's inequality gives $\E[\mathsf Z;\mathsf Z>2/\varrho]\to0$ and
$\varrho\,\E\mathsf Z^2\to0$. This proves the claim for $(U^+)_+$.

For the other side let $D^-$ be the smallest entry of $D$. It is below $-\varrho\zeta$ only if
the winner has $\mathsf Z>\zeta$ or another neighbor at gap $v$ has $U^+>\varrho\zeta+v$. The
second case has probability at most $\varrho\,\E(\mathsf Z-\zeta)_+$, whose integral over
$\zeta$ is $\frac12\varrho\,\E\mathsf Z^2\to0$. In the first case the type of the winner has law
$\int\mu_0(dx)K_0(x,\cdot)$, with density $-\log(1-\Psi)$ relative to $\mu_0$. This density has
moments of all orders. By H\"older's inequality the probability is $O(\zeta^{-9/8})$ up to
$2/\varrho$, and the remainder is negligible as before. All entries of $U$ and $D$ lie between
$D^-$ and $U^+$.
\end{proof}

\section*{Disclosure}
Generative AI (OpenAI Codex and Anthropic Claude) was used extensively in developing and
checking arguments, drafting and revising the text, preparing the computation and the
figures, and building the manuscript. AI checks do not constitute independent human review.

\end{document}